\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Optimal Coefficient in the Characteristic-p Vojta Inequality for Curves (Version 2)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2, December 22, 2026}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem*{definition*}{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{construction}[theorem]{Construction}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\numberwithin{equation}{section}
\newcommand{\Fbar}{\overline{\mathbb{F}}_p}
\newcommand{\Kbar}{\overline{K}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\eps}{\varepsilon}
\newcommand{\defeq}{\coloneqq}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\depth}{depth}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\divi}{div}

\title[The optimal coefficient in the characteristic-$p$ Vojta inequality]{The
Optimal Coefficient in the Characteristic-$p$ Vojta Inequality for Curves}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\dedicatory{Version 2, December 22, 2026}

\subjclass[2020]{Primary 11G30; Secondary 11J97, 14G05, 14H10}
\keywords{Vojta's conjecture, height inequalities, function fields of
positive characteristic, Kodaira--Spencer map, hyperelliptic curves,
elliptic curves}

\begin{document}

\begin{abstract}
Let $K$ be a function field of one variable over an algebraically closed
field of characteristic $p>0$, and let $C/K$ be a smooth projective curve of
genus $g\ge2$ whose Kodaira--Spencer map has rank $r\ge1$.  For algebraic
points $P$ of $C$ write $h(P)$ for the canonical height and $d(P)$ for the
normalized discriminant.  Kim proved $h(P)\le(2+\eps)d(P)+O(1)$ when the
Kodaira--Spencer map has maximal rank, and Kim, Thakur and Voloch extended
this to $h(P)\le\bigl((2g-2)/\min(r,g-1)+\eps\bigr)d(P)+O(1)$ for every
rank $r$; they suggested that at maximal rank the coefficient $2$ might be
replaced by $1$, as in Vojta's conjecture.  We show that in every odd
characteristic the coefficient $(2g-2)/\min(r,g-1)$ cannot be lowered, for
any $g\ge2$ and any $r$: for each pair $(g,r)$ there is a curve of
Kodaira--Spencer rank $r$ carrying separable quadratic points along which
$h/d$ tends to this coefficient.  In particular the coefficient-one
inequality fails at maximal rank.  At maximal rank the points can be chosen
with a separating hyperelliptic coordinate, with $h-2d\to\infty$, and so that,
after a quadratic base change, each fixed rational one-form on $C$ vanishes on
only finitely many of them.
The factor $2$ comes from a connected finite \'etale double cover of $C$ on
which the absolute cotangent bundle splits into two line bundles of equal
degree, one of which restricts to zero along the points.  Ratios arbitrarily
close to $2$ persist for points whose values of each fixed function on each
fixed finite cover have bounded Frobenius depth.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{The inequality}

Let $k$ be an algebraically closed field of characteristic $p>0$, let $B$ be
a smooth projective connected curve over $k$, and let $K=k(B)$.  Let $C$ be
a smooth projective geometrically integral curve over $K$ of genus $g\ge2$.
For an algebraic point $P\in C(\Kbar)$ let $K(P)$ be its field of definition
and $T_P$ the smooth projective curve over $k$ with function field $K(P)$.
Following Kim and Kim--Thakur--Voloch we measure $P$ by its canonical height
$h(P)$, a Weil height for the canonical bundle $\omega_C$, and by its
normalized discriminant
\[
  d(P)=\frac{2g(T_P)-2}{[K(P):K]};
\]
precise conventions are in Section~\ref{sec:prelim}.

Over function fields of characteristic zero, Vojta proved that
$h(P)\le(2+\eps)d(P)+O(1)$ for every $\eps>0$ \cite{Voj91}, and the
inequality with $2$ replaced by $1$ is the function-field form of his
conjecture on algebraic points \cite{Voj87}; see \cite[\S2.1]{KTV}.
In characteristic $p$ the inequalities of Kim and of Kim, Thakur and
Voloch are stated under a hypothesis on the Kodaira--Spencer map.  Let
$r(C)$ denote the rank of the
Kodaira--Spencer map
$\kappa_C\colon H^0(C,\omega_C)\to H^1(C,\cO_C)\otimes_K\Omega_{K/k}$
(Section~\ref{subsec:KS}), so $0\le r(C)\le g$.  Kim proved that if
$r(C)=g$ then
\begin{equation}\label{eq:kim}
  h(P)\le(2+\eps)\,d(P)+O_{C,\eps}(1)
\end{equation}
for every algebraic point $P$ \cite[Theorem~2]{Kim97}, \cite[Theorem~2(2)]{KTV}.  Kim,
Thakur and Voloch modified Kim's proof to obtain, for every rank,
\begin{equation}\label{eq:ktv}
  h(P)\le\Bigl(\max\Bigl(\frac{2g-2}{r(C)},\,2\Bigr)+\eps\Bigr)d(P)
  +O_{C,\eps}(1)\qquad(r(C)\ge1)
\end{equation}
\cite[\S2.2]{KTV}; they state it with the rank $i=g-r(C)$ of the kernel of
the Kodaira--Spencer map.  Since $(2g-2)/r\ge2$ exactly when $r\le g-1$, the
coefficient in \eqref{eq:ktv} is
\[
  A(g,r)\defeq\frac{2g-2}{\min(r,g-1)} .
\]

At maximal rank, Kim, Thakur and Voloch suggested that the coefficient $2$
in \eqref{eq:kim} might be replaced by $1$, as in characteristic zero.  In
their words:
``We have optimistically suggested that Vojta inequality would hold in
finite characteristic under the maximal KS rank hypothesis, but it may be
that higher order deformation theory is needed for that''
\cite[\S6.3]{KTV}; and, on the multipliers in \eqref{eq:ktv}: ``For the
height inequalities, multiplier $2g-2$ would be best under non-zero KS and
$1$ would be best under the maximal rank.  (So we understand $g=2$ at
least).  What would be the best multipliers in between?  Are they obtained
by interpolating reciprocal-linearly as in 2.2?''  \cite[\S6.0]{KTV}.
The inequality they suggest is
\begin{equation}\label{eq:one}
  h(P)\le(1+\eps)\,d(P)+O_{C,\eps}(1)\qquad\text{whenever } r(C)=g.
\end{equation}

\subsection{Results}

Our results show that \eqref{eq:ktv} is optimal in every odd characteristic,
for every genus and every rank, and in particular that \eqref{eq:one} is
false.  To state the optimality, call a point $P$ \emph{separable} if
$K(P)/K$ is separable.

\begin{definition*}
Let $p$ be a prime, $g\ge2$ and $1\le r\le g$.  A real number $A$ is
\emph{admissible for $(p,g,r)$} if the following holds for every
algebraically closed field $k$ of characteristic $p$, every function field
$K$ of one variable over $k$, every smooth projective geometrically integral
curve $C/K$ of genus $g$ with $r(C)=r$, and every $\eps>0$: there is a
constant $c=c(C,\eps)$ such that $h(P)\le(A+\eps)\,d(P)+c$ for every separable
point $P\in C(\Kbar)$.
\end{definition*}

Curves with $r(C)\ge1$ are not isotrivial (Lemma~\ref{lem:noniso}).

\begin{theorem}\label{thm:main}
Let $p$ be an odd prime, let $g\ge2$ and $1\le r\le g$.  Then $A(g,r)$ is
admissible for $(p,g,r)$, and no real number smaller than $A(g,r)$ is.
More precisely:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Kim; Kim--Thakur--Voloch)} the number $A(g,r)$ is admissible
  for $(p,g,r)$;
\item there are a smooth projective curve $C$ of genus $g$ over
  $K=\Fbar(t)$ with $r(C)=r$, and separable points $P_n\in C(\Kbar)$ with
  $[K(P_n):K]=2$, such that $h(P_n)\to\infty$ and
  $h(P_n)/d(P_n)\to A(g,r)$ as $n\to\infty$.
\end{enumerate}
\end{theorem}

Part (a) is \eqref{eq:ktv}, restricted to separable points; it holds in
every characteristic.  Part (b) is new, to our knowledge; for Kim's
statement at rank one see Section~\ref{subsec:credit}.  For $r\le g-1$
it is Proposition~\ref{prop:lowrank}, and for $r=g$ it is the following
theorem, which also shows that \eqref{eq:one} fails.

\begin{theorem}\label{thm:maxrank}
Let $p$ be an odd prime and $g\ge2$, and let $k=\Fbar$.  There are a smooth
projective curve $C_0$ of genus $g$ over the rational function field
$K_0=k(t)$ with $r(C_0)=g$, and a sequence of separable points
$P_n\in C_0(\overline{K_0})$ with $[K_0(P_n):K_0]=2$, such that
\[
  h(P_n)\to\infty,\qquad \frac{h(P_n)}{d(P_n)}\to2,\qquad
  h(P_n)-2d(P_n)\to+\infty,
\]
and such that the hyperelliptic coordinate of $P_n$ is an element of $K_0$
that is not a $p$-th power in $K_0$.  The same holds, with the same curve and
points, after the base change to a quadratic extension $K_1$ of $K_0$
which is the function field of an elliptic curve.
\end{theorem}

So \eqref{eq:one} fails for every $\eps<1$, and even $h(P)\le2d(P)+O(1)$
fails: the $\eps$ in \eqref{eq:kim} cannot be removed.  The failure of
\eqref{eq:one} is already visible in a simpler example of genus~$3$ over
$\mathbb{F}_{11}(t)$, where $h/d\to4/3$ (Example~\ref{ex:short}); there the
coordinate of each point is a $p$-th power, and the points of
Theorem~\ref{thm:maxrank} remove that feature.  They also avoid every fixed
rational tangent direction: over $K_1$, each nonzero rational one-form on
$C$ vanishes on only finitely many of the points
(Proposition~\ref{prop:nodirection}).

\emph{The mechanism.}  The curve of Theorem~\ref{thm:maxrank} has a connected
finite \'etale double cover $C'$ over $K_1$ ($C'$ maps onto the constant
elliptic curve $E$; Remark~\ref{rem:cover}(b)) whose sheaf of absolute
differentials $\Omega_{C'/k}$ is the direct sum of two line bundles of degree
$2g-2$ each, half the degree $4g-4$ of $\omega_{C'}$.  Along the lifted
points one summand restricts to zero in the differentials of the point field
while the other does not, and each summand carries about half of the height
(Proposition~\ref{prop:cover}).

Finally, the defect is not explained by Frobenius powers of a fixed
function.  For $L$ a function field of one variable over $k$ and $z\in L$
let $\depth_L(z)=\sup\{j\ge0: z\in L^{p^j}\}$.

\begin{theorem}\label{thm:depth}
Let $p$ be an odd prime, $g\ge2$, $k=\Fbar$, and let $C$ be the curve over
$K_1$ given by Construction~\ref{constr:main} (the curve used for
Theorem~\ref{thm:maxrank}).  For every real number $A<2$ there are
separable points $P_n\in C(\overline{K_1})$ with $[K_1(P_n):K_1]=2$ such that
$h(P_n)\to\infty$, the limit of $h(P_n)/d(P_n)$ exists and is greater than
$A$, and the following holds: for every integral curve $V$ over $K_1$ with a
finite morphism $V\to C$ and every $f\in K_1(V)\smallsetminus k$ there are
$n_0$ and $J$ such that $\depth_{K_1(Q)}(f(Q))\le J$ for every $n\ge n_0$ and
every closed point $Q$ of $V$ over $P_n$ at which $f$ is regular.
\end{theorem}

The bound $J$ depends on $V$ and $f$.

\subsection{Credit}
\label{subsec:credit}

The upper bound in Theorem~\ref{thm:main} is not ours: at maximal rank it is
Kim's \cite{Kim97}, and for general rank it is the bound of Kim, Thakur and
Voloch \cite[\S2.2]{KTV}.  What the present paper adds is that this bound
cannot be improved: the counterexamples of Example~\ref{ex:short},
Theorem~\ref{thm:maxrank}, Propositions~\ref{prop:nodirection}
and~\ref{prop:lowrank}, and Theorem~\ref{thm:depth}, together with the
splitting of Proposition~\ref{prop:cover} that accounts for the factor~$2$.
In odd characteristic
this answers the question of \cite[\S6.0]{KTV} quoted above: the best
multipliers, uniformly over curves of given genus and Kodaira--Spencer rank
(Theorem~\ref{thm:main}), are those of \eqref{eq:ktv}, namely $2g-2$ at rank
one, as Kim, Thakur and Voloch expected, and as Kim states for the class of all
curves with nonzero Kodaira--Spencer map on the basis of an example of
Voloch \cite[pp.~45--46]{Kim97}; and $2$, not $1$, at maximal rank.  Related work,
including an example of Voloch recorded by Kim, is discussed in
Section~\ref{sec:related}.

\subsection{Organization}

Section~\ref{sec:prelim} fixes conventions and computes the Kodaira--Spencer
pairing of a hyperelliptic curve.  Section~\ref{sec:short} gives the
genus-three example.  Section~\ref{sec:maxrank} proves
Theorem~\ref{thm:maxrank} and Proposition~\ref{prop:nodirection},
Section~\ref{sec:cover} the splitting on the \'etale double cover,
Section~\ref{sec:lowrank} the case $r\le g-1$ and Theorem~\ref{thm:main}, and
Section~\ref{sec:depth} Theorem~\ref{thm:depth}.

\subsection*{Version 2}
This version writes out in full the proofs that the first version cited
or condensed: the residue description of the Kodaira--Spencer pairing over
the imperfect field $K$ (Lemma~\ref{lem:localKS}), with the duality pairing
normalized by residues; the differentials of a hyperelliptic curve
(Lemma~\ref{lem:hyp}(a)); the additivity of the invariant differential of an
elliptic curve (Section~\ref{sec:maxrank}); and the two heights in
Proposition~\ref{prop:cover}(d).  It also gives exact references for the
results cited.  The facts about the formal group of an elliptic curve used in
Section~\ref{sec:depth} are proved in a new Lemma~\ref{lem:formal}, so
Lemmas~7.1 and~7.2 of the first version are now Lemmas~\ref{lem:slopes}
and~\ref{lem:rigidity}.  Proposition~\ref{prop:lowrank} is now stated for $N=q^n$
with $n\ge1$: as first stated it also admitted $N=1$, where its formula for
$d(P_N)$ fails when $r\ge2$.  No use of that proposition involves $N=1$.
Construction~\ref{constr:main} now says explicitly that its origin $O$ is the
point at infinity, as the proofs already assumed, and no other statement is
changed.

\section{Conventions and the Kodaira--Spencer pairing}
\label{sec:prelim}

\subsection{Heights and discriminants}
\label{subsec:heights}

Throughout, $k$ is an algebraically closed field of characteristic $p>0$,
$B$ is a smooth projective connected curve over $k$, $K=k(B)$, and $\Kbar$ is
an algebraic closure of $K$.  Places of a finite extension $L/K$ are
normalized so that their value group is $\mathbb{Z}$; their residue fields
are $k$.  For $x\in\Kbar$ choose a finite extension $L\supseteq K(x)$ and put
\[
  h(x)=\frac{1}{[L:K]}\sum_{w}\max\bigl(0,-w(x)\bigr),
\]
the sum over the places $w$ of $L$; this does not depend on $L$, and for
$x\in K\smallsetminus k$ it equals $[K:k(x)]$, the degree of $x$ as a map
$B\to\mathbb{P}^1$.  For a line bundle $M$ on a curve $C$ over $K$ we write
$h_M\colon C(\Kbar)\to\mathbb{R}$ for the height
$h_M(P)=\deg P^*\overline{M}/[K(P):K]$, where $\overline{M}$ is a line bundle
extending $M$ to a regular projective model of $C$ over $B$ and $P$ also
denotes the morphism from $T_P$ to that model; changing the model or the
extension changes $h_M$ by a bounded function \cite[\S2, p.~47]{Kim97}, since
any two such models are linked by blowups at closed points
\cite[Tag~0C5S]{Stacks}.  These are the Weil heights of \cite[Chapter~2]{BG06}.
(Such models exist, see Section~\ref{subsec:upper}; an extension
$\overline{M}$ exists because the closure in a regular model of a divisor
of $M$ is a Cartier divisor.)
We use the following standard properties.
\begin{enumerate}[label=(H\arabic*)]
\item $h_{M\otimes M'}=h_M+h_{M'}+O(1)$.
\item If $\phi\colon C\to C''$ is a morphism of curves over $K$ and $M$ is a
  line bundle on $C''$, then $h_{\phi^*M}=h_M\circ\phi+O(1)$; for
  $\phi\colon C\to\mathbb{P}^1$ and $M=\cO(1)$ this reads
  $h_{\phi^*\cO(1)}(P)=h(\phi(P))+O(1)$.
\item If $K'=k(B')\supseteq K$ is a finite extension, heights computed with
  respect to $K'$ are $[K':K]$ times heights computed with respect to $K$, up
  to $O(1)$; for the function $h$ above the equality is exact.
\end{enumerate}
With the definition above, (H1) holds exactly when $h_{M\otimes M'}$ is
computed with $\overline{M}\otimes\overline{M'}$ on a common model.  For (H2), resolve the
closure of the graph of $\phi$ in the fibre product over $B$ of models of
$C$ and $C''$ \cite[Tag~0BGP]{Stacks}; on the resulting model of $C$ the map
$\phi$ is a morphism, so $P^*\phi^*\overline{M}=(\phi\circ P)^*\overline{M}$,
and since $T_P\to T_{\phi(P)}$ has degree $[K(P):K(\phi(P))]$ this gives
(H2).  For $\phi\colon C\to\mathbb{P}^1$ and $M=\cO(1)$, extended by
$\cO(1)$ on the model $\mathbb{P}^1_B=\mathbb{P}^1_k\times B$, the degree of
$P^*\cO(1)$ is the number of poles of $\phi(P)$ on $T_P$, counted with
multiplicity (zero if $\phi(P)$ is constant), so $h_{\phi^*\cO(1)}(P)=h(\phi(P))$ for this model.  For
(H3), take over $B'$ a regular projective model that maps to the given model
over $B$, with the pulled-back extension of $M$; then $\deg P^*\overline{M}$
is multiplied by the degree $[K'(P):K(P)]$ of the curve of $K'(P)$ over
$T_P$, and since $[K'(P):K']=[K'(P):K(P)]\,[K(P):K]/[K':K]$ the height is
multiplied by $[K':K]$.

Let $C$ be a smooth projective geometrically integral curve over $K$ of
genus $g\ge2$.  The \emph{canonical height} is $h=h_{\omega_C}$, where
$\omega_C=\Omega_{C/K}$.  If $\mathcal{X}$ is a smooth projective surface
over $k$ fibred over $B$ with generic fibre $C$, as in \cite{Kim97,KTV}, its
relative dualizing sheaf $\omega_{\mathcal{X}/B}$ is a line bundle extending
$\omega_C$, so the height $\deg P^*\omega_{\mathcal{X}/B}/[K(P):K]$ used in
\cite[p.~44]{Kim97} and \cite[\S2.0]{KTV} is one of the heights
$h_{\omega_C}$ above and differs from $h$ by a bounded function; since
every statement below is either asymptotic or carries an $O(1)$ term, the
choice does not matter.  For $P\in C(\Kbar)$ we write $K(P)$ for its field of
definition (the residue field of the corresponding closed point of $C$),
$T_P$ for the smooth projective curve over $k$ with function field $K(P)$,
and
\[
  d(P)=\frac{2g(T_P)-2}{[K(P):K]}.
\]
The point $P$ is \emph{separable} if $K(P)/K$ is separable.

\subsection{Quadratic points on hyperelliptic curves}
\label{subsec:hyp}

From now on in this section $p$ is odd.  Let $F\in K[X]$ be a separable
polynomial of degree $2g+1$ or $2g+2$ with $g\ge2$, and let $C$ be the smooth
projective curve over $K$ with affine equation $Y^2=F(X)$.  It is a
hyperelliptic curve of genus $g$, and $X\colon C\to\mathbb{P}^1$ is its
hyperelliptic map.

\begin{lemma}\label{lem:hyp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The forms $X^j\,dX/Y$ $(0\le j\le g-1)$ form a basis of
  $H^0(C,\omega_C)$, and the divisor of $dX/Y$ is $(g-1)X^*(\infty)$.  Hence
  $\omega_C\cong X^*\cO_{\mathbb{P}^1}(g-1)$ and
  $h(P)=(g-1)\,h(X(P))+O(1)$ for $P\in C(\Kbar)$.
\item Let $\xi\in K$ be such that $F(\xi)$ is not a square in $K$, and let
  $P\in C(\Kbar)$ with $X(P)=\xi$.  Then $K(P)=K\bigl(\sqrt{F(\xi)}\bigr)$
  is a separable quadratic extension of $K$, and
  \[
    d(P)=2g(B)-2+\tfrac12\beta,
  \]
  where $\beta$ is the number of points of $B$ at which $F(\xi)$ has odd
  order.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $m=\deg F$ and $\tilde F(u)=u^{2g+2}F(1/u)\in K[u]$.  The polynomial
$\tilde F$ is separable.  Its roots are the $1/b$ for the nonzero roots $b$
of $F$, together with the simple root $0$ when $m=2g+1$; and
$\tilde F(0)\ne0$ when $m=2g+2$.  The curve $C$ is covered by the affine
opens $U_1=\Spec A_1$, $A_1=K[X,Y]/(Y^2-F(X))$, and $U_2=\Spec A_2$,
$A_2=K[u,v]/(v^2-\tilde F(u))$, glued over $X\ne0$ and $u\ne0$ by $u=1/X$,
$v=Y/X^{g+1}$.  Indeed, $F$ and $F'$ are coprime and $2$ is invertible, so
the localizations $A_1[1/Y]$ and $A_1[1/F'(X)]$ cover $\Spec A_1$.  They are
standard smooth, being presented by $Y^2-F$ together with $YZ-1$ or
$F'(X)Z-1$, so $A_1$ is smooth over $K$ \cite[Tag~00T7]{Stacks}, and
likewise $A_2$.  The glued scheme is integral with function field
$L=K(X)(\sqrt{F(X)})$, since $F$ is not a square in $K(X)$; it is finite
over $\mathbb{P}^1_K$ via $X$, hence proper \cite[Tag~01WN]{Stacks}; so it is
the smooth projective curve with function field $L$ \cite[Tag~0BY1]{Stacks}.

The module $\Omega_{A_1/K}$ is generated by $dX$ and $dY$ subject to
$2Y\,dY=F'(X)\,dX$ \cite[Tag~00RU]{Stacks}, and at every point $Q$ of $C$
the module $\Omega_{\cO_Q/K}$ is free of rank one \cite[Tag~02G1]{Stacks}.
Let $Q\in U_1$.  If $Y$ is a unit at $Q$, then $dY=F'(X)\,dX/(2Y)$, so $dX$
and hence $dX/Y$ generate $\Omega_{\cO_Q/K}$.  If not, then $F(X)=Y^2$ is
not a unit at $Q$, so $F'(X)$ is a unit there, $dX=2Y\,dY/F'(X)$, and
$dX/Y=2\,dY/F'(X)$ generates.  So $dX/Y$ has neither zero nor pole on $U_1$,
and in the same way $du/v$ has neither zero nor pole on $U_2$.  On
$U_1\cap U_2$ we have $dX=-du/u^2$ and $Y=v/u^{g+1}$, so
$dX/Y=-u^{g-1}\,du/v$.  Since $u$ is a local equation of $X^*(\infty)$ on
$U_2$ and a unit on $U_1\cap U_2$,
\[
  \divi(dX/Y)=(g-1)\,X^*(\infty),\qquad\text{so}\qquad
  \omega_C\cong\cO_C\bigl((g-1)X^*(\infty)\bigr)=X^*\cO_{\mathbb{P}^1}(g-1),
\]
the isomorphism being $f\mapsto f\,dX/Y$.

Now let $f\,dX/Y$ be a global section of $\omega_C$, that is,
$\divi(f)+(g-1)X^*(\infty)\ge0$.  Then $f$ is regular on $U_1$, so
$f\in A_1=K[X]\oplus K[X]\,Y$, say $f=a(X)+b(X)Y$.  The automorphism
$Y\mapsto-Y$, $v\mapsto-v$ of $C$ fixes $X$ and hence $X^*(\infty)$, so
$a(X)$ and $b(X)Y$ also satisfy the condition, as $2$ is invertible.  If
$c\in K[X]$ has degree $e$, then $c(1/u)=u^{-e}c^*(u)$ with $c^*(0)\ne0$, so
$\ord_Q c(X)=-e\,\ord_Q(u)$ at each point $Q$ over $\infty$.  Hence
$\divi(c(X))+jX^*(\infty)\ge0$ holds if and only if $e\le j$.  This gives
$\deg a\le g-1$.  If $b\ne0$, then $(b(X)Y)^2=b(X)^2F(X)$ would satisfy the
condition with $j=2g-2$, which is impossible since its degree is
$2\deg b+m\ge2g+1$.  So $b=0$.  Conversely, the forms $X^j\,dX/Y$ with
$0\le j\le g-1$ are global sections by the same count, and they are
linearly independent over $K$.  So they form a basis of $H^0(C,\omega_C)$.
In particular $\dim_KH^0(C,\omega_C)=g$, so $C$ has genus $g$.  The height
formula follows from $\omega_C\cong X^*\cO_{\mathbb{P}^1}(g-1)$ by (H1) and
(H2).

The computation uses neither $g\ge2$ nor any property of $K$ beyond
$\operatorname{char}K\ne2$.  For a separable cubic $F$ (so $g=1$) it shows
that $dX/Y$ has neither zeros nor poles on the elliptic curve $Y^2=F(X)$.

(b) Since $Y(P)^2=F(\xi)$ and $X(P)=\xi\in K$, we have
$K(P)=K(Y(P))=K(\sqrt{F(\xi)})$, of degree $2$ because $F(\xi)$ is not a
square, and separable because $p\ne2$.  The cover $T_P\to B$ has degree~$2$,
is tame, and is branched exactly at the $\beta$ points where $F(\xi)$ has odd
order.  Indeed, at a point $v$ of $B$ with uniformizer $\varpi$ write
$F(\xi)=\varpi^{2a+\varepsilon}w$ with $w$ a unit and $\varepsilon\in\{0,1\}$,
and put $z=\sqrt{F(\xi)}/\varpi^a$.  If $\varepsilon=0$, then $z^2=w$, which
is \'etale over $\cO_v$ because its discriminant $4w$ is a unit.  If
$\varepsilon=1$, then $z^2=\varpi w$ is an Eisenstein equation, and $v$ is
totally ramified, with index~$2$.
Over each of these $\beta$ points lies a single point of $T_P$, with residue
field $k$ and ramification index $2$, tame because $p\ne2$, and $T_P\to B$ is
\'etale elsewhere.  The Riemann--Hurwitz formula
\cite[Tags~0C1C, 0C1D, 0C1F]{Stacks} (see also \cite[IV.2.4]{Har77}), which
applies because $T_P$ and $B$ are integral and proper over the algebraically
closed field $k$, so that $H^0(T_P,\cO)=H^0(B,\cO)=k$ \cite[Tag~0BUG]{Stacks},
therefore
gives $2g(T_P)-2=2(2g(B)-2)+\beta$; divide by $[K(P):K]=2$.
\end{proof}

\begin{remark*}
The statement of (a) over $K$ also follows from the same statement over the
perfect field $\Kbar$, as follows.  Let $\mathrm{pr}\colon\bar C=C\otimes_K\Kbar\to C$ be
the projection.  Then $\mathrm{pr}^*\omega_C=\omega_{\bar C}$ \cite[Tag~01V0]{Stacks}
and $H^0(\bar C,\omega_{\bar C})=H^0(C,\omega_C)\otimes_K\Kbar$
\cite[Tag~02KH]{Stacks}.  So the forms $X^j\,dX/Y$, which are defined over
$K$, are global sections over $K$ and form a $K$-basis as soon as they are
global sections over $\Kbar$ and form a $\Kbar$-basis (a rational section
over $K$ whose pullback is regular is regular, since
$(H^0(C,\omega_C)\otimes_K\Kbar)\cap(\omega_C)_\eta=H^0(C,\omega_C)$).  Likewise, two
effective Cartier divisors on $C$ whose pullbacks to $\bar C$ agree are
equal: their ideal sheaves $I$ and $J$ satisfy
$\bigl((I+J)/I\bigr)\otimes_K\Kbar=0=\bigl((I+J)/J\bigr)\otimes_K\Kbar$, and
$K\to\Kbar$ is faithfully flat.  So the identity
$\divi(dX/Y)=(g-1)X^*(\infty)$ over $K$ follows from the one over $\Kbar$.
\end{remark*}

\subsection{The Kodaira--Spencer map}
\label{subsec:KS}

Since $k$ is perfect, $\Omega_{K/k}$ is one-dimensional over $K$
\cite[Tag~02G1]{Stacks} (applied to $B$), and it is spanned by $dt$ for any
$t\in K$ that is not a $p$-th power \cite[Tag~07P2]{Stacks}; we let
$\partial$ be the derivation of $K$ over $k$ with $\partial t=1$.  For a
smooth projective geometrically integral curve $C/K$ the sequence
\begin{equation}\label{eq:cotangent}
  0\longrightarrow\cO_C\otimes_K\Omega_{K/k}\longrightarrow\Omega_{C/k}
  \longrightarrow\omega_C\longrightarrow0
\end{equation}
is exact \cite[Tag~02K4]{Stacks}, because $C\to\operatorname{Spec}K$ is
smooth, and its connecting homomorphism is the Kodaira--Spencer map
$\kappa_C\colon H^0(C,\omega_C)\to H^1(C,\cO_C)\otimes_K\Omega_{K/k}$.  This
is the map of \cite[\S2.0]{KTV} on the generic fibre.  Its rank is $r(C)$.
Identifying $\Omega_{K/k}$ with $K$ by $dt$ and composing with the residue
pairing $\langle\ ,\ \rangle\colon H^1(C,\cO_C)\times H^0(C,\omega_C)\to K$
described below, which is perfect, we obtain the \emph{Kodaira--Spencer
pairing}
\[
  b_C(\alpha,\beta)=\langle\kappa_C(\alpha),\beta\rangle
  \qquad(\alpha,\beta\in H^0(C,\omega_C)),
\]
a bilinear form whose rank is $r(C)$.  Any other normalization of the
duality pairing, for instance through another isomorphism
$H^1(C,\omega_C)\cong K$, multiplies $b_C$ by a nonzero constant and does
not change its rank.

\smallskip\noindent\emph{R\'epartitions.}  Let $L=K(C)$.  For a closed point
$Q$ of $C$ the local ring $\cO_Q=\cO_{C,Q}$ is a discrete valuation ring with
fraction field $L$, and its residue field $\kappa(Q)$ is finite over $K$.
For a locally free sheaf $M$ of finite rank on $C$ let $M_\eta$ be its
generic stalk and $M_Q\subseteq M_\eta$ its stalk at $Q$.  Let $R(M)$ be the
group of families $(m_Q)_Q$, indexed by the closed points, with
$m_Q\in M_\eta$ for all $Q$ and $m_Q\in M_Q$ for almost all $Q$; let
$R(M)(0)=\prod_QM_Q$; and embed $M_\eta$ in $R(M)$ diagonally.  (An element
of $M_\eta$ is a section of $M$ over a dense open set, whose complement is
finite, so it lies in $M_Q$ for almost all $Q$.)  Then
\[
  H^0(C,M)=M_\eta\cap R(M)(0),\qquad
  H^1(C,M)\cong R(M)/\bigl(R(M)(0)+M_\eta\bigr),
\]
functorially in $M$.  Indeed, let $\mathcal{J}(M)$ be the sheaf with
$\mathcal{J}(M)(U)=M_\eta$ for every nonempty open $U$, the restriction maps
being the identity, and let $\mathcal{Q}(M)$ be the sheaf with
$\mathcal{Q}(M)(U)=\bigoplus_{Q\in U}M_\eta/M_Q$, the sum over the closed
points of $U$, the restriction maps being the projections; it is a sheaf
because every open subset of $C$ is quasi-compact.  Both are
$\cO_C$-modules, and both are flasque, since their restriction maps are
surjective.  The inclusions $M(U)\subseteq M_\eta$ and the maps
$m\mapsto(m\bmod M_Q)_{Q\in U}$ give a sequence
$0\to M\to\mathcal{J}(M)\to\mathcal{Q}(M)\to0$, which is exact because it is
exact on stalks: at a closed point $Q$ it reads
$0\to M_Q\to M_\eta\to M_\eta/M_Q\to0$, and at the generic point it reads
$0\to M_\eta\to M_\eta\to0\to0$.  Flasque modules are acyclic
\cite[Tag~09SY]{Stacks}.  So the cohomology sequence gives
$H^0(C,M)=\ker\bigl(M_\eta\to\bigoplus_QM_\eta/M_Q\bigr)$, and its connecting
homomorphism $\partial_M$ induces an isomorphism from
$\operatorname{coker}\bigl(M_\eta\to\bigoplus_QM_\eta/M_Q\bigr)$ onto
$H^1(C,M)$, where $\bigoplus_QM_\eta/M_Q=R(M)/R(M)(0)$.  A morphism $M\to N$
of locally free sheaves induces a morphism of these sequences, so the
identification is functorial by the naturality of connecting
homomorphisms.  (This is Serre's description of $H^1$ by r\'epartitions.
Tate uses the same resolution for $M=\cO_C$ \cite[pp.~156--157]{Tat68}.)

\smallskip\noindent\emph{Residues.}  For a closed point $Q$ of $C$ let
$\Res_Q\colon\Omega_{L/K}\to K$ be Tate's residue
\cite[\S3, Definition, p.~154]{Tat68}.  It is defined for a connected
regular curve proper over an arbitrary ground field, here $K$, and at every
closed point, with no condition on $\kappa(Q)$.  We use four of its
properties.
\begin{enumerate}[label=(\roman*)]
\item $\Res_Q$ is $K$-linear \cite[Theorem~1, p.~151, and \S3]{Tat68}.
\item $\Res_Q$ vanishes on $(\omega_C)_Q=\Omega_{\cO_Q/K}$
  \cite[(R2), p.~152]{Tat68}, since this module is generated by the forms
  $f\,dg$ with $f,g\in\cO_Q$.
\item $\sum_Q\Res_Q(\omega)=0$ for every $\omega\in\Omega_{L/K}$, the sum
  running over all closed points of $C$, with almost all terms zero
  \cite[Theorem~3 and its Corollary, p.~155]{Tat68}.
\item If $\pi$ is a uniformizer at $Q$ and $h\in\cO_Q$, then
  $\Res_Q(h\,d\pi/\pi)=\operatorname{Tr}_{\kappa(Q)/K}\bigl(h(Q)\bigr)$.  This
  is \cite[(R4), p.~153]{Tat68} with $g=\pi$ and $A=\widehat{\cO}_Q$: then
  $A\cap\pi A=\pi A$, and $h$ acts on $A/\pi A=\kappa(Q)$ as
  multiplication by $h(Q)$.
\end{enumerate}
Property (iv) is where the trace from the residue field enters.  At a
$K$-rational point, $\Res_Q(f\,dg)$ is the coefficient of $\pi^{-1}$ in the
Laurent expansion of $f\,dg/d\pi$ \cite[Theorem~2, p.~155]{Tat68}.

\smallskip\noindent\emph{Duality.}  The residue trace
\[
  t\colon H^1(C,\omega_C)\to K,\qquad
  t\bigl[(\omega_Q)_Q\bigr]=\sum_Q\Res_Q(\omega_Q),
\]
is well defined: the sum is finite by (ii), and it vanishes on
$R(\omega_C)(0)$ by (ii) and on the diagonal $\Omega_{L/K}$ by (iii).  It is
$K$-linear by (i).  It is nonzero.  Since $C$ is smooth over $K$, there is a
closed point $Q$ with $\kappa(Q)/K$ separable \cite[Tag~056U]{Stacks}, so
some $z\in\kappa(Q)$ has $\operatorname{Tr}_{\kappa(Q)/K}(z)\ne0$
\cite[Tag~0BIL]{Stacks}.  Lift $z$ to $h\in\cO_Q$ and choose a uniformizer
$\pi$ at $Q$.  The r\'epartition equal to $h\,d\pi/\pi$ at $Q$ and to $0$
elsewhere has $t$-value $\operatorname{Tr}_{\kappa(Q)/K}(z)\ne0$, by (iv).

On the other hand, \cite[Tag~0BS2, (5) and (6)]{Stacks} gives isomorphisms
$\Phi_{\mathcal{F}}\colon\operatorname{Hom}(\mathcal{F},\omega_C)\to
\operatorname{Hom}_K\bigl(H^1(C,\mathcal{F}),K\bigr)$, functorial in the
quasi-coherent sheaf $\mathcal{F}$.  Here $\omega_C=\Omega_{C/K}$ is identified
with the dualizing module by (6), and we fix such an identification.  Put
$t_0=\Phi_{\omega_C}(\mathrm{id})$.  For $\varphi\in
\operatorname{Hom}(\mathcal{F},\omega_C)$, naturality with respect to
$\varphi$ gives $\Phi_{\mathcal{F}}(\varphi)=t_0\circ H^1(\varphi)$.  Since
$\operatorname{Hom}(\omega_C,\omega_C)=H^0(C,\cO_C)=K$
\cite[Tag~0BUG]{Stacks}, the space $H^1(C,\omega_C)$ is one-dimensional and
$t_0\ne0$.  Hence $t=c\,t_0$ with $c\in K^\times$.  Now take
$\mathcal{F}=\cO_C$, and let $\beta\in H^0(C,\omega_C)$ also denote the map
$\cO_C\to\omega_C$, $f\mapsto f\beta$.  The pairing
\[
  \langle\xi,\beta\rangle\defeq t\bigl(H^1(\beta)(\xi)\bigr)
  \qquad(\xi\in H^1(C,\cO_C),\ \beta\in H^0(C,\omega_C))
\]
is $c$ times the isomorphism $\Phi_{\cO_C}$, so it is perfect.  By the
functoriality of the r\'epartition description, $H^1(\beta)$ sends the
class of $(f_Q)_Q$ to the class of $(f_Q\beta)_Q$; therefore
\[
  \bigl\langle[(f_Q)_Q],\beta\bigr\rangle=\sum_Q\Res_Q(f_Q\beta).
\]
This is the pairing used in the definition of $b_C$.

If $K'/K$ is a finite separable extension, then
$\Omega_{K'/k}=\Omega_{K/k}\otimes_KK'$ and
$\Omega_{C_{K'}/k}=\Omega_{C/k}\otimes_KK'$, so \eqref{eq:cotangent} base
changes to the corresponding sequence for $C_{K'}=C\otimes_KK'$; since
cohomology commutes with flat base change \cite[Tag~02KH]{Stacks},
$\kappa_{C_{K'}}=\kappa_C\otimes_KK'$ and $r(C_{K'})=r(C)$.  The same holds
for the extension of a finite constant field to its algebraic closure, which
we use once, in Example~\ref{ex:short}.

For $K'/K$ finite separable the residue pairing is also compatible with the
base change.  Let $\mathrm{pr}\colon C_{K'}\to C$ be the projection, which is
finite and \'etale, and let $t'$ be the residue trace of $C_{K'}$ over $K'$.
For a locally free $M$ on $C$, the maps $M_\eta\to(\mathrm{pr}^*M)_\eta$ and
$M_\eta/M_Q\to\bigoplus_{Q'\mid Q}(\mathrm{pr}^*M)_\eta/(\mathrm{pr}^*M)_{Q'}$
form a morphism from the resolution of $M$ used above to the direct image of
the resolution of $\mathrm{pr}^*M$.  So the pullback
$H^1(C,M)\to H^1(C_{K'},\mathrm{pr}^*M)$, whose $K'$-linear extension is the
base change isomorphism, sends the class of $(m_Q)_Q$ to the class of the
family whose component at $Q'$ is $m_{\mathrm{pr}(Q')}$.  Let $Q$, $h$, $\pi$
and $z$ be as in the proof that $t\ne0$, and let $\xi_0\in H^1(C,\omega_C)$
be the class of the r\'epartition used there.  Its pullback is the class of
the r\'epartition equal to $h\,d\pi/\pi$ at the points $Q'$ over $Q$ and to
$0$ elsewhere.  Since $\mathrm{pr}$ is \'etale, $\pi$ is a uniformizer at
each $Q'$, and $\kappa(Q)\otimes_KK'=\prod_{Q'\mid Q}\kappa(Q')$; so by (iv)
the value of $t'$ on this class is
$\sum_{Q'\mid Q}\operatorname{Tr}_{\kappa(Q')/K'}\bigl(h(Q')\bigr)
=\operatorname{Tr}_{\kappa(Q)/K}(z)=t(\xi_0)$.  Thus the $K'$-linear forms
$t'$ and $t\otimes_KK'$ on the one-dimensional space
$H^1(C_{K'},\omega_{C_{K'}})=H^1(C,\omega_C)\otimes_KK'$ agree on the
nonzero vector $\xi_0\otimes1$, so they are equal.  With
$\kappa_{C_{K'}}=\kappa_C\otimes_KK'$ and the same $dt$, this gives
$b_{C_{K'}}(\alpha\otimes1,\beta\otimes1)=b_C(\alpha,\beta)$.

\begin{lemma}\label{lem:noniso}
If $r(C)\ge1$, then $C$ is not isotrivial: there is no curve $C_0$ over $k$
with $C\otimes_K\Kbar\cong C_0\otimes_k\Kbar$.
\end{lemma}

\begin{proof}
Suppose such a $C_0$ exists.  The scheme $\Isom_K(C,C_0\otimes_kK)$ is
finite and unramified over $K$, because $g\ge2$ \cite[Theorem~1.11]{DM69};
so it is the spectrum of a finite product of finite separable extensions of
$K$, and it is nonempty since it has a $\Kbar$-point.  Hence
$C\otimes_KK''\cong C_0\otimes_kK''$ for a finite separable extension $K''$
of $K$.  For the constant curve $C_0\otimes_kK''$, the generic fibre of
$C_0\times B''\to B''$ (with $k(B'')=K''$), the sequence
\eqref{eq:cotangent} is split by
$\Omega_{C_0\times B''/k}=\mathrm{pr}_1^*\Omega_{C_0/k}\oplus\mathrm{pr}_2^*\Omega_{B''/k}$,
so its Kodaira--Spencer map is zero.  By base change $\kappa_C\otimes_KK''=0$,
so $\kappa_C=0$.
\end{proof}

For a $K$-linear derivation $\theta$ of the function field $K(C)$ and a form
$\alpha\in\Omega_{K(C)/K}$ we write $\alpha(\theta)\in K(C)$ for the
contraction.  The following lemma computes $b_C$ from local lifts of
$\partial$; it is the residue description of the connecting homomorphism.

\begin{lemma}\label{lem:localKS}
Let $D$ be a derivation of $K(C)$ over $k$ with $D|_K=\partial$, and for
each closed point $Q$ of $C$ let $D_Q$ be a derivation of the local ring
$\cO_{C,Q}$ over $k$ with $D_Q|_K=\partial$.  Then, with a sign that does not
depend on $\alpha$ and $\beta$,
\[
  b_C(\alpha,\beta)=\pm\sum_Q\Res_Q\bigl(\alpha(D-D_Q)\,\beta\bigr)
  \qquad(\alpha,\beta\in H^0(C,\omega_C)),
\]
where the sum runs over the closed points of $C$ and has only finitely many
nonzero terms; one may take $D_Q=D$ at every $Q$ with
$D(\cO_{C,Q})\subseteq\cO_{C,Q}$, and the corresponding terms vanish.
\end{lemma}

\begin{proof}
We use the r\'epartitions, residues and residue pairing described before
the lemma; $L=K(C)$.  The terms of \eqref{eq:cotangent} are locally free:
$\cO_C\otimes_K\Omega_{K/k}=\cO_C\,dt$ and $\omega_C$ are invertible, and
$\Omega_{C/k}$, an extension of one by the other, is locally free of rank
two.  The stalks of $\Omega_{C/k}$ are $(\Omega_{C/k})_Q=\Omega_{\cO_Q/k}$
and $(\Omega_{C/k})_\eta=\Omega_{L/k}$ \cite[Tag~00RT]{Stacks}.

\emph{Step 1: connecting homomorphisms.}  Let
$0\to M'\to M\xrightarrow{\ \lambda\ }M''\to0$ be an exact sequence of locally
free sheaves on $C$, with connecting homomorphism
$\delta\colon H^0(C,M'')\to H^1(C,M')$.  Let $m''\in H^0(C,M'')$, choose
$\tilde m\in M_\eta$ with $\lambda(\tilde m)=m''$, and for each closed point $Q$
choose $\tilde m_Q\in M_Q$ with $\lambda(\tilde m_Q)=m''$.  We claim that the
family $(\tilde m_Q-\tilde m)_Q$, whose terms lie in $M'_\eta$, belongs to
$R(M')$ and represents $\delta(m'')$.  The generic stalks form an exact
sequence of $L$-vector spaces, so there is an $L$-linear retraction
$s\colon M_\eta\to M'_\eta$ of the inclusion.  Replacing $\tilde m$ by
$\tilde m-s(\tilde m)$ changes the family by an element of the diagonal
$M'_\eta$, which does not change its class; so we may assume
$s(\tilde m)=0$.  The maps $M(U)\to M'_\eta=\mathcal{J}(M')(U)$,
$m\mapsto s(m)$, form a morphism of $\cO_C$-modules
$\sigma\colon M\to\mathcal{J}(M')$ whose restriction to $M'$ is the
inclusion $M'\to\mathcal{J}(M')$.  So $\sigma$ and the induced map
$\bar\sigma\colon M''\to\mathcal{Q}(M')$ form, with the identity of $M'$, a
morphism from $0\to M'\to M\to M''\to0$ to
$0\to M'\to\mathcal{J}(M')\to\mathcal{Q}(M')\to0$.  By the naturality of
connecting homomorphisms, $\delta=\partial_{M'}\circ H^0(\bar\sigma)$.  The
component at $Q$ of the global section $\bar\sigma(m'')$ of
$\mathcal{Q}(M')$ is $s(\tilde m_Q)\bmod M'_Q$.  Since
$\tilde m_Q-\tilde m\in M'_\eta$ and $s(\tilde m)=0$, we have
$s(\tilde m_Q)=s(\tilde m_Q-\tilde m)=\tilde m_Q-\tilde m$.  Hence
$\bar\sigma(m'')$ is the image of $(\tilde m_Q-\tilde m)_Q$ in
$\bigoplus_QM'_\eta/M'_Q$.  In particular this family lies in $R(M')$, and
its class is $\delta(m'')$.

\emph{Step 2: the Kodaira--Spencer map.}  Let $\alpha\in H^0(C,\omega_C)$.
Choose a lift $\tilde\alpha\in\Omega_{L/k}$ of $\alpha$ and, at each $Q$, a
lift $\tilde\alpha_Q\in\Omega_{\cO_Q/k}$.  By Step 1 applied to
\eqref{eq:cotangent}, the family $(\tilde\alpha_Q-\tilde\alpha)_Q$ lies in
$R(\cO_C\otimes_K\Omega_{K/k})=R(\cO_C)\,dt$ and represents $\kappa_C(\alpha)$.
Choose the lifts so that $\tilde\alpha(D)=0$ and $\tilde\alpha_Q(D_Q)=0$,
where $D_Q$ is extended to a derivation of $L$.  Starting from any lift
$\hat\alpha$, the form $\hat\alpha-\hat\alpha(D)\,dt$ is again a lift, because
$\hat\alpha(D)\,dt$ lies in the kernel $L\,dt$ of $\Omega_{L/k}\to\Omega_{L/K}$,
and it kills $D$ because $dt(D)=\partial t=1$.  At $Q$ the same works with
$D_Q$, since $\hat\alpha_Q(D_Q)\in\cO_Q$.  Write
$\tilde\alpha-\tilde\alpha_Q=f_Q\,dt$ with $f_Q\in L$.  Evaluating at $D_Q$
gives
\[
  f_Q=(\tilde\alpha-\tilde\alpha_Q)(D_Q)=\tilde\alpha(D_Q)
  =\tilde\alpha(D_Q-D)=\alpha(D_Q-D).
\]
The last equality holds because $D_Q-D$ kills $K$, so the $L$-linear form
$\omega\mapsto\omega(D_Q-D)$ on $\Omega_{L/k}$ kills $L\,dt$ and factors
through $\Omega_{L/K}$.  Hence $\kappa_C(\alpha)$ is the class of
$\bigl(\alpha(D-D_Q)\bigr)_Q$ times $dt$, and by the residue description of
$\langle\ ,\ \rangle$,
\[
  b_C(\alpha,\beta)=\sum_Q\Res_Q\bigl(\alpha(D-D_Q)\,\beta\bigr).
\]
With the identification of $H^1$ through $\partial_{M}$ the sign is $+$.

\emph{Step 3: finiteness.}  The element $\tilde\alpha$ of the generic stalk
lies in $\Omega_{\cO_Q/k}$ for all but finitely many $Q$.  At every such $Q$,
$f_Q\,dt=\tilde\alpha-\tilde\alpha_Q$ lies in
$\Omega_{\cO_Q/k}\cap L\,dt=\cO_Q\,dt$, because the stalk of
\eqref{eq:cotangent} at $Q$ is exact and $(\omega_C)_Q\to(\omega_C)_\eta$ is
injective.  So $f_Q\beta\in\Omega_{\cO_Q/K}$, and its residue vanishes by
property (ii).  Hence only finitely many terms are nonzero, whatever the
$D_Q$.  Moreover $D(\cO_Q)\subseteq\cO_Q$ for all but finitely many $Q$.
Indeed, on an affine open $\Spec A\subseteq C$ with $A=K[x_1,\dots,x_n]$ we
have $D(A)\subseteq A[D(x_1),\dots,D(x_n)]$, because $D|_K=\partial$ maps $K$
into $K$; so $D(\cO_Q)\subseteq\cO_Q$ at every $Q\in\Spec A$ at which the
finitely many $D(x_i)\in L$ are regular.  At such $Q$ we may take $D_Q=D$,
and then $f_Q=\alpha(D_Q-D)=0$.  (Derivations $D_Q$ as in the statement exist at every $Q$:
the stalk of \eqref{eq:cotangent} at $Q$ splits, being a sequence of free
$\cO_Q$-modules, so some $\cO_Q$-linear map $\Omega_{\cO_Q/k}\to\cO_Q$ sends
$dt$ to $1$.  The corresponding derivation restricts on $K$ to $\partial$,
because $da=\partial(a)\,dt$ in $\Omega_{K/k}$ for $a\in K$.)
\end{proof}

\begin{lemma}\label{lem:hypKS}
Let $p$ be odd and let $C\colon Y^2=F(X)$ be as in
Section~\ref{subsec:hyp}.  Let $b_1,\dots,b_m\in K^{\mathrm{sep}}$ be the
roots of $F$ $(m=\deg F)$, and extend $\partial$ to $K^{\mathrm{sep}}$.  Then
for $0\le j,l\le g-1$,
\begin{equation}\label{eq:hypKS}
  b_C\Bigl(X^j\frac{dX}{Y},\,X^l\frac{dX}{Y}\Bigr)
  =\pm2\sum_{i=1}^m\frac{\partial(b_i)\,b_i^{\,j+l}}{F'(b_i)} ,
\end{equation}
with a sign independent of $j$ and $l$.  In particular, if exactly $r$ of the
roots, say $b_1,\dots,b_r$, satisfy $\partial(b_i)\ne0$, and $r\le g$, then
$r(C)=r$.
\end{lemma}

\begin{proof}
By the base-change property we may replace $K$ by $K(b_1,\dots,b_m)$, a
finite separable extension, and assume $b_i\in K$ (in all applications below
the $b_i$ already lie in $K$).  For a polynomial $H\in
K[X]$ write $H^\partial$ for the polynomial obtained by applying $\partial$
to its coefficients.  Define a derivation $D$ of $K(C)$ by $D|_K=\partial$,
$D(X)=0$ and $D(Y)=F^\partial(X)/(2Y)$; it is well defined because
$D(Y^2-F(X))=2Y\,D(Y)-F^\partial(X)-F'(X)D(X)=0$.  It is regular at every
point with $X$ finite and $Y\ne0$, since $D(X)$ and $D(Y)$ lie in the local
ring there, which is a localization of $K[X,Y]$.  At infinity use $u=1/X$ and $v=Y/X^{g+1}$, with
$v^2=\tilde F(u)\defeq u^{2g+2}F(1/u)$; then $D(u)=0$ and
$D(v)=\tilde F^\partial(u)/(2v)$.  If $\deg F=2g+2$, then $v$ is a unit at the
points over $u=0$, and $D$ is regular there.  If $\deg F=2g+1$, then
$\tilde F(u)=u\hat F(u)$ with $\hat F(0)\ne0$ and
$\tilde F^\partial=u\hat F^\partial$, so $D(v)=u\hat F^\partial(u)/(2v)$; at the
point over $u=0$ we have $\ord u=2$ and $\ord v=1$, so $D$ is regular there.

Let $Q_i$ be the point of $C$ over $X=b_i$.  Define $D_{Q_i}$ by
$D_{Q_i}|_K=\partial$, $D_{Q_i}(Y)=0$ and
$D_{Q_i}(X)=-F^\partial(X)/F'(X)$; it is a derivation of $K(C)$ (the same
check), and it is regular at $Q_i$ because $F'(b_i)\ne0$.  The difference
$\theta_i=D-D_{Q_i}$ is $K$-linear with $\theta_i(X)=F^\partial(X)/F'(X)$.
For $\alpha=P_1(X)\,dX/Y$ and $\beta=P_2(X)\,dX/Y$ we get, using $Y^2=F(X)$,
\[
  \alpha(\theta_i)\,\beta=\frac{P_1(X)P_2(X)F^\partial(X)}{F'(X)F(X)}\,dX .
\]
Write $F(X)=(X-b_i)F_i(X)$, so that $F_i(b_i)=F'(b_i)\ne0$.  The point $Q_i$
is $K$-rational and $Y$ is a uniformizer there, since
$X-b_i=Y^2w$ with $w=1/F_i(X)$ a unit at $Q_i$.  The function
$\varphi_i=P_1(X)P_2(X)F^\partial(X)/(F'(X)F_i(X))$ is regular at $Q_i$ with
value $\rho_i=P_1(b_i)P_2(b_i)F^\partial(b_i)/F'(b_i)^2$, and
\[
  \alpha(\theta_i)\beta=\varphi_i\,\frac{dX}{X-b_i}
  =(\varphi_i-\rho_i)\Bigl(\frac{2\,dY}{Y}+\frac{dw}{w}\Bigr)
  +\rho_i\,\frac{2\,dY}{Y}+\rho_i\,\frac{dw}{w}.
\]
The first term is regular at $Q_i$, because $\varphi_i-\rho_i$ is divisible
by $Y$, and so is the last term.  So by properties (ii) and (iv) the
residue at $Q_i$ is $2\rho_i$, twice the residue of
$\varphi_i\,dX/(X-b_i)$ on the $X$-line at $b_i$.
Differentiating $F(b_i)=0$ gives
$F^\partial(b_i)=-F'(b_i)\,\partial(b_i)$.  Hence
\[
  \Res_{Q_i}\bigl(\alpha(\theta_i)\beta\bigr)
  =-2\,\frac{\partial(b_i)\,P_1(b_i)P_2(b_i)}{F'(b_i)} ,
\]
and Lemma~\ref{lem:localKS} gives \eqref{eq:hypKS}, the basis being that of
Lemma~\ref{lem:hyp}(a).

For the last assertion, the matrix \eqref{eq:hypKS} equals
$\pm2\,V^{\mathsf T}WV$, where $V=(b_i^{\,j})_{1\le i\le r,\,0\le j\le g-1}$ and
$W=\mathrm{diag}\bigl(\partial(b_i)/F'(b_i)\bigr)_{i\le r}$.  The $b_i$ are
distinct and $r\le g$, so the Vandermonde matrix $V$ has rank $r$; $W$ is
invertible; hence $V^{\mathsf T}WV$ has rank $r$.
\end{proof}

Kim, Thakur and Voloch compute Kodaira--Spencer matrices of Thue curves and
of superelliptic curves in a similar way \cite[\S5]{KTV}.

\subsection{The upper bound}
\label{subsec:upper}

We state the bound \eqref{eq:ktv} in the form in which we use it.

\begin{theorem}[Kim \cite{Kim97,Kim00}; Kim--Thakur--Voloch {\cite[\S2.2]{KTV}}]
\label{thm:upper}
Let $C/K$ be a smooth projective geometrically integral curve of genus
$g\ge2$ with $r(C)\ge1$.  For every $\eps>0$ there is a constant
$c=c(C,\eps)$ such that
\[
  h(P)\le\Bigl(\max\Bigl(\frac{2g-2}{r(C)},2\Bigr)+\eps\Bigr)d(P)+c
\]
for every algebraic point $P\in C(\Kbar)$.
\end{theorem}

For $r(C)=g$ this is \cite[Theorem~2]{Kim97}, whose proof is completed in
\cite{Kim00}, as stated in \cite[Theorem~2(2)]{KTV}; for general $r(C)$ it
is the Claim of \cite[\S2.2]{KTV}, stated there with $i=g-r(C)$ as the rank
of the kernel of the Kodaira--Spencer map; the proof given there consists of
the modifications to the proof in \cite{Kim97} that it describes.  The
erratum \cite{Kim00}
corrects the proof in \cite[\S4]{Kim97}: the base change made there must be
separable for the hypothesis on the Kodaira--Spencer map to be preserved, and
the descent argument needs a map of surfaces to be separable, the inseparable
case being reduced to the separable one by a factorization; the statements of
Kim's theorems are not changed.
Kim, Thakur and Voloch work with a smooth projective surface $\mathcal{X}$
over $k$ fibred over $B$ with geometrically connected fibres and generic fibre
$C$.  Such a model exists: the normalization of the closure of $C$ in some
$\mathbb{P}^n_B$ is excellent, so it has a resolution of singularities by
normalized blowups \cite[Theorem, p.~151]{Lip78}, \cite[Tag~0BGP]{Stacks}; this
resolution is projective over $B$ and regular, hence smooth over the perfect
field $k$, and its fibres are geometrically connected by Zariski's
connectedness theorem, since the direct image of its structure sheaf is
$\cO_B$, the model being normal and $H^0(C,\cO_C)=K$.

\section{A first example}
\label{sec:short}

\begin{example}\label{ex:short}
Let $p=11$, $k=\overline{\mathbb{F}}_{11}$, $K=k(t)$, and let $C$ be the
smooth projective curve over $K$ with affine equation
\[
  Y^2=F(X),\qquad F(X)=\prod_{i=0}^{4}(X-i)\prod_{j=1}^{3}(X-t-j).
\]
Then $C$ has genus $3$ and $r(C)=3$.  For $n\ge1$ put $N=11^n$ and let
$P_n\in C(\Kbar)$ be a point with $X(P_n)=t^N$.  Then $P_n$ is separable,
$[K(P_n):K]=2$, and
\[
  h(P_n)=2N+O(1),\qquad d(P_n)=\frac{3N+1}{2},\qquad
  \frac{h(P_n)}{d(P_n)}\longrightarrow\frac43 .
\]
In particular \eqref{eq:one} fails for $C$ for every $\eps<1/3$.  The curve
is defined over $\mathbb{F}_{11}(t)$ and the points over quadratic
extensions of $\mathbb{F}_{11}(t)$, and the same values are obtained if the
constant field is taken to be $\mathbb{F}_{11}$.
\end{example}

\begin{proof}
The eight roots $0,1,2,3,4,t+1,t+2,t+3$ of $F$ are distinct and $\deg F=8$,
so $C$ has genus $3$.  Apply Lemma~\ref{lem:hypKS} with $\partial=d/dt$: the
roots $0,\dots,4$ have $\partial=0$, and the three roots $t+j$ have
$\partial(t+j)=1$; hence $r(C)=3$.

Put $\xi=t^N$.  Since $i^N=i$ for $i\in\mathbb{F}_{11}$,
\[
  F(\xi)=\prod_{i=0}^{4}(t-i)^N\prod_{j=1}^{3}\bigl(t^N-t-j\bigr).
\]
Each factor $t^N-t-j$ has derivative $-1$, so it has $N$ simple zeros; the
zero sets for different $j$ are disjoint; and $t=i$ is not a zero of
$t^N-t-j$, whose value there is $-j\ne0$.  So $F(\xi)$ has odd order exactly
at the five points $t=i$ (order $N$, which is odd) and at the $3N$ zeros of
the last three factors, and it has even degree $8N$, so even order at
infinity.  Thus $\beta=3N+5>0$, $F(\xi)$ is not a square, and
Lemma~\ref{lem:hyp}(b) with $g(B)=0$ gives $d(P_n)=-2+(3N+5)/2=(3N+1)/2$.  By
Lemma~\ref{lem:hyp}(a), $h(P_n)=2h(t^N)+O(1)=2N+O(1)$.

Over the constant field $\mathbb{F}_{11}$ the Kodaira--Spencer rank is the
same by base change (Section~\ref{subsec:KS}).  The field
$\mathbb{F}_{11}(t)(\sqrt{F(\xi)})$ is ramified over $\mathbb{F}_{11}(t)$, so
$\mathbb{F}_{11}$ is algebraically closed in it, since a constant field
extension would be unramified.  Hence the curve over $\mathbb{F}_{11}$ with
this function field is geometrically irreducible \cite[Tag~054Q]{Stacks},
and geometrically reduced because $\mathbb{F}_{11}$ is perfect; so its degree
over $\mathbb{F}_{11}(t)$ and its genus do not change when the constants are
extended to $\overline{\mathbb{F}}_{11}$ \cite[Tag~02KH]{Stacks}, and neither
do the heights, when over $\mathbb{F}_{11}$ the places are weighted by their
degrees, so that $h(x)=[\mathbb{F}_{11}(t):\mathbb{F}_{11}(x)]$ for
$x\in\mathbb{F}_{11}(t)\smallsetminus\mathbb{F}_{11}$.
\end{proof}

Here $X(P_n)=t^N$ is a $p$-th power in $K$.  The points of the next section
have coordinates that are not $p$-th powers, and the ratio there tends
to~$2$.

\section{Maximal rank: the coefficient two}
\label{sec:maxrank}

In this section $p$ is odd, $g\ge2$, $u=g-1$ and $D=2u=2g-2$, and $k$ is an
algebraically closed field of characteristic $p$.

\begin{construction}\label{constr:main}
Let $E$ be the elliptic curve over $k$ with affine equation $y^2=G(x)$,
where $G\in k[x]$ is a separable cubic; let $O$, the unique point at
infinity of its smooth projective model (there is exactly one, because
$\deg G=3$ is odd), be its origin and
$\omega=dx/y$, an invariant differential.  Choose $c_1,\dots,c_u\in E(k)$
such that the $D$ points $\pm c_1,\dots,\pm c_u$ are pairwise distinct (that
is, $c_j\notin E[2]$ and $c_j\ne\pm c_l$ for $j\ne l$), and list them as
$a_1,\dots,a_D$.  Let $K_1=k(E)$ be the function field of a second copy of
$E$, let $b\in E(K_1)$ be its generic point, and put $x_b=x(b)$, $y_b=y(b)$,
\[
  \gamma=b^*\omega=\frac{dx_b}{y_b}\in\Omega_{K_1/k},\qquad K_0=k(x_b),
\]
so $[K_1:K_0]=2$ and $K_0$ is a rational function field.  Put
\[
  r_i=x(a_i-b),\quad y_i=y(a_i-b)\quad(1\le i\le D),\qquad
  B(X)=\prod_{i=1}^{D}(X-r_i),\qquad F(X)=G(X)B(X),
\]
and let $C$ be the smooth projective curve over $K_1$ with affine equation
$Y^2=F(X)$.
\end{construction}

For a $k$-scheme $S$ and morphisms $\phi,\psi\colon S\to E$ over $k$, put
$\phi+\psi=\mu\circ(\phi,\psi)$, where $\mu\colon E\times_kE\to E$ is the
group law; on points over a field this is the usual addition
\cite[I, Remark~4.11(b); II, 1.6]{Mil21} (see also \cite[III.3.6]{Sil09}),
and $(\phi+\psi)\circ f=\phi\circ f+\psi\circ f$ for every $f\colon S'\to S$.
For $m\in\mathbb{Z}$ let $[m]\colon E\to E$ be the morphism inducing
$P\mapsto mP$ on $E(k)$ (iterate $+$ for $m\ge0$, and put
$[-m]=[-1]\circ[m]$).  Two morphisms from a reduced $k$-scheme of finite type
to $E$ that agree on $k$-points are equal (see the first paragraph of the
proof of Lemma~\ref{lem:formal}, which uses only the group law), so
identities such as $[m+1]=[m]+\mathrm{id}$ and $[m]+[-m]=[0]$ hold as
morphisms.  Write
$\phi^*\colon H^0(E,\Omega_{E/k})\to H^0(S,\Omega_{S/k})$ for the pullback of
forms; when $S$ is the spectrum of a field $L$, the target is $\Omega_{L/k}$.
A constant morphism, that is, one factoring through a point
$\Spec k\to E$, pulls every form back to $0$, because $\Omega_{k/k}=0$; for
$a\in E(k)$ let $c_a$ be the constant morphism with value $a$.  We
claim that
\[
  (\phi+\psi)^*\omega=\phi^*\omega+\psi^*\omega
  \qquad\text{for all $k$-schemes $S$ and all $\phi,\psi\colon S\to E$}.
\]
The form $\omega=dx/y$ has neither zeros nor poles on $E$: this is the case
$g=1$ of the computation in the proof of Lemma~\ref{lem:hyp}(a), which does
not use $g\ge2$.  So
$\Omega_{E/k}=\cO_E\,\omega$, and
$\Omega_{E\times E/k}=\mathrm{pr}_1^*\Omega_{E/k}\oplus\mathrm{pr}_2^*\Omega_{E/k}$
\cite[Tag~01V1]{Stacks} is free with basis $\mathrm{pr}_1^*\omega$,
$\mathrm{pr}_2^*\omega$.  By flat base change
\cite[Tag~02KH]{Stacks},
$\mathrm{pr}_{2*}\cO_{E\times E}=\cO_E\otimes_kH^0(E,\cO_E)$, and
$H^0(E,\cO_E)=k$ \cite[Tag~0BUG]{Stacks}, so $H^0(E\times E,\cO)=k$.  Hence
$\mu^*\omega=\lambda_1\,\mathrm{pr}_1^*\omega+\lambda_2\,\mathrm{pr}_2^*\omega$ with
$\lambda_1,\lambda_2\in k$.  Pull back along $i_1=(\mathrm{id},c_O)\colon E\to E\times E$.
Then $\mu\circ i_1=\mathrm{id}$, $\mathrm{pr}_1\circ i_1=\mathrm{id}$ and
$\mathrm{pr}_2\circ i_1$ is constant, so $\omega=\lambda_1\omega$ and $\lambda_1=1$.  In
the same way $i_2=(c_O,\mathrm{id})$ gives $\lambda_2=1$.  Finally,
$(\phi+\psi)^*\omega=(\phi,\psi)^*\mu^*\omega
=(\phi,\psi)^*\mathrm{pr}_1^*\omega+(\phi,\psi)^*\mathrm{pr}_2^*\omega
=\phi^*\omega+\psi^*\omega$.

Consequently $[m]^*\omega=m\,\omega$ for $m\in\mathbb{Z}$.  Indeed $[0]$ is
constant; $[m+1]=[m]+\mathrm{id}$ gives the case $m\ge0$ by induction; and
$[m]+[-m]=[0]$ gives the case $m<0$.  For $a\in E(k)$ the morphism
$z\mapsto a-z$ is $c_a+[-1]$.  So it pulls $\omega$ back to $-\omega$, that is,
$d\bigl(x(a-z)\bigr)=-y(a-z)\,\omega$; at the generic point this reads
\begin{equation}\label{eq:dxab}
  d\,x(a-b)=-y(a-b)\,\gamma .
\end{equation}
Likewise translation by $a$, which is $c_a+\mathrm{id}$, preserves $\omega$.

\begin{lemma}\label{lem:constr}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $r_i$ are pairwise distinct and not in $k$, and $G(r_i)=y_i^2\ne0$.
  Hence $F$ is separable of degree $2g+1$, and $C$ is a hyperelliptic curve
  of genus $g$.
\item The coefficients of $B$ lie in $K_0$, so $C=C_0\otimes_{K_0}K_1$ for
  the curve $C_0\colon Y^2=G(X)B(X)$ over $K_0$.
\item With $\partial=d/dx_b$ on $K_1$ we have $\partial(r_i)=-y_i/y_b$ and
  $F'(r_i)=y_i^2B'(r_i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $r_i=r_j$ then $a_i-b=\pm(a_j-b)$, so $a_i=a_j$ or $[2]b=a_i+a_j$.
The second is impossible because $[2]b$ is the point given by the
nonconstant morphism $[2]$, so it is not a constant point.  The function
$z\mapsto x(a_i-z)$ on $E$ is nonconstant, so $r_i\notin k$.  The equation of
$E$ gives $G(r_i)=y_i^2$, which is nonzero because the roots of $G$ lie in
$k$.  So the $D+3=2g+1$ roots of $F$ are distinct.
(b) The nontrivial automorphism $\sigma$ of $K_1/K_0$ is induced by $[-1]$,
so $\sigma(r_i)=x(a_i+b)=x(-a_i-b)$.  Since $\{-a_i\}=\{a_i\}$, $\sigma$
permutes the $r_i$, and the coefficients of $B$ are $\sigma$-invariant.
(c) The first formula is \eqref{eq:dxab} divided by $dx_b$; the second holds
because $F'=G'B+GB'$ and $B(r_i)=0$.
\end{proof}

\begin{proposition}\label{prop:rank}
$r(C)=g$ and $r(C_0)=g$.
\end{proposition}

\begin{proof}
The roots of $F$ are the three roots of $G$, which lie in $k$, and
$r_1,\dots,r_D$.  By Lemma~\ref{lem:hypKS} with $t=x_b$ and
Lemma~\ref{lem:constr}(c), for a polynomial $P\in K_1[X]$ of degree at most
$g-1$ and $0\le l\le g-1$,
\[
  b_C\Bigl(P(X)\frac{dX}{Y},\,X^l\frac{dX}{Y}\Bigr)
  =\mp\frac{2}{y_b}\sum_{i=1}^{D}\frac{P(r_i)\,r_i^{\,l}}{y_i\,B'(r_i)} .
\]
So $P(X)\,dX/Y$ lies in the kernel of $b_C$ if and only if
\begin{equation}\label{eq:kernel}
  \sum_{i=1}^{D}\frac{P(r_i)\,r_i^{\,l}}{y_i\,B'(r_i)}=0\qquad(0\le l\le g-1).
\end{equation}
Suppose that $P\ne0$ satisfies \eqref{eq:kernel}.  Put
$w_i=P(r_i)/(y_iB'(r_i))$ and $S(Z)=\sum_iw_iB(Z)/(Z-r_i)\in K_1[Z]$.  Then
$S(r_i)=w_iB'(r_i)=P(r_i)/y_i$, and at $Z=\infty$
\[
  \frac{S(Z)}{B(Z)}=\sum_{i=1}^{D}\frac{w_i}{Z-r_i}
  =\sum_{l\ge0}\Bigl(\sum_iw_ir_i^{\,l}\Bigr)Z^{-l-1},
\]
whose coefficients of $Z^{-1},\dots,Z^{-g}$ vanish by \eqref{eq:kernel}.
Hence $S/B=O(Z^{-g-1})$ and $\deg S\le D-g-1=g-3$; for $g=2$ this means
$S=0$.

Consider the function $H=P(x)-y\,S(x)$ on the elliptic curve $E$ over $K_1$.
It is nonzero, because $P\ne0$ and $1,y$ are linearly independent over
$K_1(x)$.  Its only pole is at $O$, of order at most
$\max\bigl(2(g-1),\,3+2(g-3)\bigr)=D$.  It vanishes at the $D$ distinct
points $a_i-b\in E(K_1)$, because $H(a_i-b)=P(r_i)-y_iS(r_i)=0$.  A nonzero
function has as many zeros as poles, so $\divi(H)=\sum_i(a_i-b)-D\,(O)$, and
by Abel's theorem, applied over an algebraic closure of $K_1$
\cite[I, Proposition~4.10 and Remark~4.11(c)]{Mil21} (see also
\cite[III.3.5]{Sil09}),
$\sum_i(a_i-b)=O$ in $E(K_1)$, that is, $[D]b=\sum_ia_i$.  The right side is
a constant point, while $[D]b$ is the point given by the morphism $[D]$,
which is nonconstant because it has degree $D^2\ne0$ (also when $p\mid D$).
This contradiction shows that $b_C$ is nondegenerate, so $r(C)=g$.  Since
$K_1/K_0$ is separable of degree $2$, base change gives $r(C_0)=g$.
\end{proof}

\begin{lemma}\label{lem:disc}
Let $m\ge2$ be an integer with $p\nmid m(m-1)$, let $s$ be the inseparable
degree of the isogeny $[m+1]$ of $E$, and let $P\in C(\overline{K_1})$ be a
point with $X(P)=x([m]b)$.  If $m$ is sufficiently large (it suffices that
$(m-1)^2>8D$), then $P$ is separable, $[K_1(P):K_1]=2$, and
\[
  h(P)=2u\,m^2+O(1),\qquad
  d(P)=u\Bigl(\frac{(m+1)^2}{s}+(m-1)^2\Bigr)-c,\quad 0\le c\le4D^2,
\]
where the $O(1)$ term is bounded independently of $m$.
\end{lemma}

\begin{proof}
Put $\xi=x([m]b)\in K_1$.  Then
$F(\xi)=G(\xi)B(\xi)=y([m]b)^2\prod_{i}\phi_i$ with
$\phi_i=x([m]b)-x(a_i-b)$, and $y([m]b)\ne0$ because $[m]b$ is not a
constant point.  We regard elements of $K_1=k(E)$ as functions of a variable
point $z\in E$, so $\phi_i(z)=x([m]z)-x(a_i-z)$.

On $E\times E$ the function $\Phi(z_1,z_2)=x(z_1)-x(z_2)$ has divisor
\[
  \divi\Phi=\Delta+\Delta^-
  -2\bigl(\{O\}\times E\bigr)-2\bigl(E\times\{O\}\bigr),
\]
where $\Delta=\{z_1=z_2\}$ and $\Delta^-=\{z_1=-z_2\}$.  Indeed, on the generic
fibre of either projection $\Phi$ has simple zeros at $\pm$ the generic
point and a double pole at $O$, which accounts for every prime divisor, and
$\Delta$, $\Delta^-$ are the pullbacks of the reduced point $O$ by the smooth
morphisms $(z_1,z_2)\mapsto z_1-z_2$ and $z_1+z_2$.  Pull back by
$\psi_i(z)=([m]z,\,a_i-z)$.  The function $\psi_i^*\Phi=\phi_i$ is not
identically zero, since otherwise $[m\pm1]$ would be constant; nor is
$\psi_i(E)$ contained in $\{O\}\times E$ or $E\times\{O\}$, because $[m]$ and
$z\mapsto a_i-z$ are nonconstant, so $\psi_i^*$ is defined on every component
of $\divi\Phi$ and $\divi\phi_i=\psi_i^*\divi\Phi$; and
$\psi_i^*\Delta=[m+1]^*(a_i)$, $\psi_i^*\Delta^-=[m-1]^*(-a_i)$,
$\psi_i^*(\{O\}\times E)=[m]^*(O)$ and $\psi_i^*(E\times\{O\})=(a_i)$.  Hence
\begin{equation}\label{eq:divphi}
  \divi\phi_i=[m+1]^*(a_i)+[m-1]^*(-a_i)-2\,[m]^*(O)-2\,(a_i).
\end{equation}
Since $p\nmid m-1$, the isogeny $[m-1]$ is separable of degree $(m-1)^2$, so
$[m-1]^*(-a_i)$ is a sum of $(m-1)^2$ distinct points with multiplicity one
(by the argument below, applied to $[m-1]$, whose inseparable degree is $1$).
The divisor $[m+1]^*(a_i)$ is a sum of $(m+1)^2/s$ distinct points, each
with multiplicity $s$.  Indeed, put $\alpha=[m+1]$, an isogeny of degree
$(m+1)^2$ \cite[Lecture~5, Theorem~5.25]{Sut21}, and choose $z_0\in E(k)$
with $\alpha(z_0)=a_i$, which exists because the isogeny $\alpha$ is
surjective.  Write $\tau_w$ for translation by $w$.  Since
$\alpha\circ\tau_{z_0}=\tau_{a_i}\circ\alpha$, we have
$\tau_{z_0}^*\alpha^*(a_i)=\alpha^*(O)$; and since $\alpha\circ\tau_w=\alpha$
for $w\in\ker\alpha$, all points of $\ker\alpha=\alpha^{-1}(O)$, which is
the support of $\alpha^*(O)$, have the same multiplicity $e$ in
$\alpha^*(O)$.  Hence $\alpha^*(a_i)=e\sum_{w\in\ker\alpha}(z_0+w)$.
Comparing degrees \cite[Tag~0AYZ]{Stacks} gives $e\cdot\#\ker\alpha=(m+1)^2$
(here the degree of an isogeny in the sense of
\cite[Lecture~4, Definition~4.31]{Sut21}, $\max(\deg u,\deg v)$ for its
$x$-coordinate $u/v$, is its degree $[k(E):\alpha^*k(E)]$ as a finite
morphism, because $k(x)$ has degree $\max(\deg u,\deg v)$ over
$\alpha^*k(x)=k(u/v)$, since $x$ is a root of $u(T)-(u/v)\,v(T)\in k(u/v)[T]$,
which has degree $\max(\deg u,\deg v)$ and is irreducible by Gauss's lemma,
being of degree one in the transcendental $u/v$ with coprime coefficients
$u$, $v$,
while $k(E)\supset k(x)$ and
$\alpha^*k(E)\supset\alpha^*k(x)$ both have degree~$2$), and $\#\ker\alpha$
is the separable degree of $\alpha$
\cite[Lecture~5, Theorem~5.8 and Definition~5.6]{Sut21}, so $e=s$, where
separable and inseparable degrees are those of
\cite[Lecture~5, Definition~5.6]{Sut21}, here and in the proof of
Theorem~\ref{thm:maxrank} (see also \cite[III.4.10]{Sil09}).  In particular $s$ is a power of $p$, hence odd.
Let $Z_i^+$ and $Z_i^-$ be the supports of $[m+1]^*(a_i)$ and
$[m-1]^*(-a_i)$.  The sets $Z_1^+,\dots,Z_D^+$ are pairwise disjoint, and so
are $Z_1^-,\dots,Z_D^-$, because the $a_i$ are distinct.  A point of
$Z_i^+\cap Z_j^-$ satisfies $[m+1]z=a_i$ and $[m-1]z=-a_j$, hence
$[2]z=a_i+a_j$; so the set of points lying in some $Z_i^+$ and in some
$Z_j^-$ has at most $4D^2$ elements; call its cardinality $c$.  By
\eqref{eq:divphi}, and because $s$ is odd while the last two terms of
\eqref{eq:divphi} are even, the order of $\prod_i\phi_i$ at a point is
congruent modulo $2$ to the number of the sets $Z_1^\pm,\dots,Z_D^\pm$
containing it.  A point lies in at most one $Z_i^+$ and at most one $Z_j^-$,
so this order is odd exactly at the points lying in exactly one of these
sets.  The same holds for $F(\xi)$, which differs from $\prod_i\phi_i$ by a
square.  Hence the number of points
where $F(\xi)$ has odd order is
\[
  \beta=D\Bigl(\frac{(m+1)^2}{s}+(m-1)^2\Bigr)-2c\ \ge\ D(m-1)^2-8D^2 ,
\]
which is positive when $(m-1)^2>8D$.  Then $F(\xi)$ is not a square, and
Lemma~\ref{lem:hyp}(b) with $g(B)=g(E)=1$ gives $[K_1(P):K_1]=2$, separability,
and $d(P)=\beta/2$, which is the stated formula.  Finally $x\circ[m]$ has
degree $2m^2$, so $h(\xi)=2m^2$ and Lemma~\ref{lem:hyp}(a) gives
$h(P)=2u\,m^2+O(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maxrank}]
Let $k=\Fbar$ and take $C$, $C_0$, $K_1$, $K_0$ from
Construction~\ref{constr:main}; then $r(C_0)=r(C)=g$ by
Proposition~\ref{prop:rank}.  For $n\ge1$ let $N=p^n$, $m=N-1$, and let
$P_n\in C(\overline{K_1})$ be a point with $X(P_n)=x([N-1]b)$.  Then
$p\nmid m(m-1)$, since $m\equiv-1$ and $m-1\equiv-2\pmod p$.  The isogeny
$[m+1]=[N]$ has degree $N^2$ and kernel $E[N]$, so its
inseparable degree is $s_n=N^2/\#E[N]$
\cite[Lecture~5, Theorems~5.8 and~5.25, Definition~5.6]{Sut21}; and
$E[N]=E[p^n]$ is cyclic of order $N$ or trivial, according as $E$ is
ordinary or supersingular (since $E[p]$ is the $p$-torsion of $E[p^n]$)
\cite[Lecture~6, Theorem~6.1 and
Definition~6.2]{Sut21} (see also \cite[III.6.4 and V.3.1]{Sil09}).  So
$s_n\in\{N,N^2\}$ and $s_n\ge N$.
For $n$ large Lemma~\ref{lem:disc} applies; we discard the finitely many
other $n$.  It gives, over $K_1$,
\[
  h(P_n)=2u(N-1)^2+O(1),\qquad
  d(P_n)=u\Bigl((N-2)^2+\frac{N^2}{s_n}\Bigr)-c_n,\quad0\le c_n\le4D^2.
\]
Since $N^2/s_n\le N$, we get $h(P_n)\to\infty$, $h(P_n)/d(P_n)\to2$, and
\[
  h(P_n)-2d(P_n)=2u\Bigl(2N-3-\frac{N^2}{s_n}\Bigr)+2c_n+O(1)
  \ge2u(N-3)+O(1)\longrightarrow+\infty .
\]
The coordinate $X(P_n)=x([N-1]b)$ satisfies
$d\,X(P_n)=y([N-1]b)\,(N-1)\gamma=-y([N-1]b)\,\gamma\ne0$, by
$[N-1]^*\omega=(N-1)\omega$; so it is not a $p$-th power in $K_1$.  This
proves the statements over $K_1$.

Now descend to $K_0$.  By Lemma~\ref{lem:constr}(b), $C=C_0\otimes_{K_0}K_1$,
and $X(P_n)\in K_0$ because $x([m](-b))=x([m]b)$.  So $P_n$ is a point of
$C_0$; $F(X(P_n))\in K_0$ is not a square in $K_1$, hence not in $K_0$, so
$[K_0(P_n):K_0]=2$ and $P_n$ is separable over $K_0$, and
$K_1(P_n)=K_1K_0(P_n)$.  By (H3), heights over $K_1$ are twice heights over
$K_0$ up to $O(1)$.  For the discriminants, let $T_0$ and $T_1$ be the curves
with function fields $L_0=K_0(P_n)$ and $L_1=K_1(P_n)$.  Then $[L_1:L_0]=2$, since otherwise $L_0=K_1$ (both
are quadratic over $K_0$) and $F(X(P_n))$ would be a square in $K_1$,
and $L_1=L_0(y_b)$ with $y_b^2=G(x_b)$, so $T_1\to T_0$ is a double cover
branched only at places of $L_0$ where $G(x_b)$ has odd order.  These lie over
the four points of the $x_b$-line where $G(x_b)$ has odd order (the roots of
$G$ and $\infty$), and $T_0$ has at most two places over each, so the number
$\delta$ of branch points satisfies $0\le\delta\le8$.  The cover
$T_1\to T_0$ is separable, and over each branch point lies a single point,
with residue field $k$ and ramification index~$2$, tame because $p\ne2$
(by the local computation in the proof of Lemma~\ref{lem:hyp}(b)).
The Riemann--Hurwitz formula \cite[Tags~0C1C, 0C1D, 0C1F]{Stacks} (here
$H^0(T_i,\cO)=k$, as in Lemma~\ref{lem:hyp}(b)) therefore
gives $2g(T_1)-2=2(2g(T_0)-2)+\delta$, so the discriminant of $P_n$ over
$K_1$ is twice its discriminant over $K_0$ plus $\delta/2$.  Hence over $K_0$
the height and the discriminant are half those over $K_1$, up to $O(1)$, and
the three limits persist.  Finally $X(P_n)\in K_0$ is not a $p$-th power in
$K_0$, because its differential is nonzero.  Since $K_0=k(x_b)$ is a rational
function field, this proves Theorem~\ref{thm:maxrank}.
\end{proof}

In the rest of the paper, $P_n$ denotes, over $K_1$, the points of this proof
unless another sequence is specified.

\begin{proposition}\label{prop:nodirection}
Let $P_n\in C(\overline{K_1})$ be the points of the proof of
Theorem~\ref{thm:maxrank}, and let $0\ne\beta\in\Omega_{K_1(C)/k}$.  For all
sufficiently large $n$, $\beta$ is regular at $P_n$ and its image
$P_n^*\beta\in\Omega_{K_1(P_n)/k}$ is nonzero.  In particular, for every
$f\in K_1(C)$ with $df\ne0$, $f(P_n)$ is not a $p$-th power in $K_1(P_n)$ for
all sufficiently large $n$.
\end{proposition}

\begin{proof}
The forms $\gamma$ and $dX$ form a basis of $\Omega_{K_1(C)/k}$ over
$K_1(C)$, so $\beta=A\gamma+A'\,dX$ with $A,A'\in K_1(C)$.  The points $P_n$
are pairwise distinct, since their coordinates $x([N-1]b)$ are, so for $n$
large $P_n$ is not a pole of $A$ or $A'$.  Since
$d\,X(P_n)=-y([N-1]b)\,\gamma$,
\[
  P_n^*\beta=\bigl(A(P_n)-A'(P_n)\,y([N-1]b)\bigr)\gamma ,
\]
and $\gamma\ne0$ in $\Omega_{K_1(P_n)/k}$ because $K_1(P_n)/K_1$ is
separable.  If $A'=0$ then $A\ne0$ and $A(P_n)=0$ for only finitely many $n$.
If $A'\ne0$ and $P_n^*\beta=0$, then, since $y([N-1]b)^2=G(X(P_n))$, the
function $A^2-A'^2G(X)$ vanishes at $P_n$.  This function is nonzero: $G(X)$
is not a square in $K_1(C)=K_1(X)\bigl(\sqrt{G(X)B(X)}\bigr)$, because an
element of $K_1(X)$ is a square there only if it or its product with
$G(X)B(X)$ is a square in $K_1(X)$, and neither $G(X)$ nor $G(X)^2B(X)$ is,
as $G$ and $B$ are squarefree and nonconstant.  So it has only finitely many
zeros, and $P_n^*\beta\ne0$ for $n$ large.  If $f(P_n)=z^p$ with
$z\in K_1(P_n)$, then $P_n^*(df)=d(f(P_n))=0$; this proves the last
assertion.
\end{proof}

\begin{remark}\label{rem:finite}
Consequently, if finitely many nonzero forms
$\beta_1,\dots,\beta_\ell\in\Omega_{K_1(C)/k}$ are fixed, the points $P_n$
with $n$ large satisfy $P_n^*\beta_i\ne0$ for every $i$, and along them
$h/d\to2$ (Theorem~\ref{thm:maxrank}).  Excluding the points tangent to
finitely many fixed rational directions therefore does not lower the
coefficient below~$2$ for this curve.
\end{remark}

\section{The \'etale double cover}
\label{sec:cover}

We keep the notation of Section~\ref{sec:maxrank}, over $K_1$.  The
following proposition explains the factor $2$ in Theorem~\ref{thm:maxrank}.

\begin{proposition}\label{prop:cover}
Let $C'$ be the smooth projective curve over $K_1$ with function field
$K_1(C)(U)$, where $U^2=G(X)$, and let $\pi\colon C'\to C$ be the projection.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\pi$ is finite \'etale of degree $2$, and $C'$ is geometrically
  integral of genus $2g-1$.
\item The functions $X,U$ define a morphism $\nu\colon C'\to E_{K_1}$ over
  $K_1$ of degree $2$, branched exactly at the $2D$ points $\pm(a_i-b)$ of
  $E(K_1)$.  Let $W_+$ (resp.\ $W_-$) be the sum of the ramification points
  over the points $a_i-b$ (resp.\ $b-a_i$), $1\le i\le D$.
\item The forms $\alpha_\pm=dX/U\pm\gamma$ are global sections of
  $\Omega_{C'/k}$; $\alpha_\pm$ vanishes exactly on $W_\pm$, to order one; and
  the subbundles they generate give
  \[
    \Omega_{C'/k}=\cO_{C'}(W_+)\oplus\cO_{C'}(W_-),\qquad
    \deg W_+=\deg W_-=D=2g-2 .
  \]
\item Each $P_n$ lifts to a point $P_n'\in C'(K_1(P_n))$ with
  $\nu(P_n')=[N-1]b$.  For this lift $P_n'^{\,*}\alpha_+=0$ and
  $P_n'^{\,*}\alpha_-=-2\gamma\ne0$ in $\Omega_{K_1(P_n)/k}$, and
  \[
    h_{\cO(W_+)}(P_n')=\tfrac{D}{2}N^2+O(1),\qquad
    h_{\cO(W_-)}(P_n')=\tfrac{D}{2}(N-2)^2+O(1).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) On $C$ the function $X-e$, for a root $e$ of $G$, has a double zero at
the point over $X=e$ and a double pole at the unique point over $X=\infty$
(as $\deg F$ is odd), so $G(X)$ has even divisor.  The argument at the end of
the proof of Proposition~\ref{prop:nodirection}, with $\overline{K_1}$ in
place of $K_1$, shows that $G(X)$ is not a square in $\overline{K_1}(C)$.
Hence $K_1(C)(U)$ is a quadratic extension, $C'$ is geometrically integral,
and, as $p\ne2$ and the divisor of $G(X)$ is even, $\pi$ is unramified,
hence \'etale.  The curves $C'$ and $C$ are smooth, proper and geometrically
integral over $K_1$, so $H^0(C',\cO_{C'})=H^0(C,\cO_C)=K_1$
\cite[Tag~0BUG]{Stacks}, and the Riemann--Hurwitz formula
\cite[Tags~0C1C, 0C1D, 0C1F]{Stacks}, with no ramification term, gives
$2g(C')-2=2(2g-2)$.

(b) Put $V=Y/U$, so $V^2=B(X)$ and $K_1(C')=K_1(X,U,V)$.  Since $K_1(X,U)$ is
the function field of $E_{K_1}$, the map $\nu=(X,U)$ is the double cover of
$E_{K_1}$ given by $V^2=B(X)$.  On $E_{K_1}$ the function $X-r_i$ has simple
zeros at $\pm(a_i-b)$, which are not $2$-torsion, and a double pole at $O$;
and the $2D$ points $\pm(a_i-b)$ are distinct, because $a_i-b=b-a_j$ would
give $[2]b=a_i+a_j$.  So $B(X)$ has simple zeros exactly at these points and
even order at $O$, and $\nu$ is branched exactly there.  Each branch point has
one ramification point, of index $2$, so $\nu^*(a_i-b)=2R_i^+$ and
$\nu^*(b-a_i)=2R_i^-$ with $W_\pm=\sum_iR_i^\pm$.

(c) Regard $\nu$ and $b$ as morphisms from $C'$ to $E$ over $k$.  Then
$\alpha_+=(\nu+b)^*\omega$ and $\alpha_-=(\nu-b)^*\omega$, because
$\nu^*\omega=dX/U$ and $b^*\omega=\gamma$; so $\alpha_\pm$ are global
sections of $\Omega_{C'/k}$.  Let $R=R_i^+$, a $K_1$-rational point.  By
\eqref{eq:cotangent} for $C'$, the fibre of $\Omega_{C'/k}$ at $R$ is an
extension of $\omega_{C'}\otimes\kappa(R)$ by $\Omega_{K_1/k}$, and the
pullback $R^*$ along the section $R$ is a retraction of the inclusion of
$\Omega_{K_1/k}$; so an element of the fibre is zero if its images in
$\omega_{C'}\otimes\kappa(R)$ and under $R^*$ are zero.  The image of
$\alpha_+$ in $\omega_{C'}$ is the relative form $dX/U=\nu^*(dx/y)$, which
vanishes on the ramification divisor $W_++W_-$ of $\nu$ (to order one, since
$\nu$ is tame and $dx/y$ has no zeros).  And $R^*\alpha_+=((\nu+b)\circ R)^*\omega$
with $(\nu+b)(R)=a_i$, a constant point, whose pullback of $\omega$ is
zero.  So $\alpha_+$ vanishes at every point of $W_+$; likewise $\alpha_-$
vanishes on $W_-$, as $(\nu-b)(R_i^-)=-a_i$.

Next, $\alpha_+\wedge\alpha_-=-2\,(dX/U)\wedge\gamma$.  Under the isomorphism
$\det\Omega_{C'/k}\cong\omega_{C'}\otimes\Omega_{K_1/k}$ given by
\eqref{eq:cotangent} this is $-2\,(dX/U)\otimes\gamma$, whose divisor is
$W_++W_-$, each point with multiplicity one.  For a section of a rank-two
bundle let $\ord_R$ be the least order at $R$ of its coordinates in a local
frame; then $\ord_R(\alpha_+\wedge\alpha_-)\ge\ord_R\alpha_++\ord_R\alpha_-$.
At $R\in W_+$ the left side is $1$ and $\ord_R\alpha_+\ge1$, so
$\ord_R\alpha_+=1$ and $\ord_R\alpha_-=0$; symmetrically on $W_-$; and off
$W_+\cup W_-$ both orders are $0$.  Hence $\alpha_\pm$ is a nowhere vanishing
section of $\Omega_{C'/k}(-W_\pm)$, so it defines a subbundle
$\cO(W_\pm)\subseteq\Omega_{C'/k}$.  The determinant of the resulting map
$\cO(W_+)\oplus\cO(W_-)\to\Omega_{C'/k}$ is $\alpha_+\wedge\alpha_-$, viewed
as a section of $\det\Omega_{C'/k}\otimes\cO(-W_+-W_-)$, which has no zeros;
so the map is an isomorphism.

(d) The element $y([N-1]b)\in K_1$ is nonzero and satisfies
$y([N-1]b)^2=G(X(P_n))$, so there is a point $P_n'$ of $C'$ over $P_n$, defined
over $K_1(P_n)$, with $U(P_n')=y([N-1]b)$ and $V(P_n')=Y(P_n)/y([N-1]b)$;
then $\nu(P_n')=[N-1]b$.  Hence $(\nu+b)(P_n')=[N]b$ and $(\nu-b)(P_n')=[N-2]b$, and
$P_n'^{\,*}\alpha_+=b^*[N]^*\omega=N\gamma=0$,
$P_n'^{\,*}\alpha_-=(N-2)\gamma=-2\gamma$, which is nonzero because
$K_1(P_n)/K_1$ is separable.
For the heights we use the following fact.  Let $\Delta=\sum_an_a(a)$ be a
divisor on $E$ with all $a\in E(k)$, viewed on $E_{K_1}$.  For
$Q\in E(K_1)$ let $\phi_Q\colon E\to E$ be the morphism of curves over $k$
with $Q=\phi_Q\circ b$, which exists because the rational map from the base
curve $E$ defined by $Q$ extends to a morphism \cite[Tag~0BXZ]{Stacks}.
Put $\deg\phi_Q=0$ if $\phi_Q$ is constant.  Then
\[
  h_{\cO(\Delta)}(Q)=\deg(\Delta)\deg(\phi_Q)+O(1)
  \qquad(Q\in E(K_1)),
\]
with the $O(1)$ depending on $\Delta$ but not on $Q$.  By (H1), applied
also with $M=M'=\cO$ to get $h_{\cO}=O(1)$ and hence $h_{M^{-1}}=-h_M+O(1)$,
it suffices to treat $\Delta=(a)$.  Let $x_a=x\circ\tau_{-a}\colon E\to\mathbb{P}^1$,
where $\tau_{-a}(z)=z-a$.  Its only pole is a double pole at $a$, so
$x_a^*\cO(1)\cong\cO(2(a))$ on $E_{K_1}$, and (H2) gives
$h_{\cO(2(a))}(Q)=h\bigl(x_a(Q)\bigr)+O(1)$.  The point
$x_a(Q)\in\mathbb{P}^1(K_1)$ is given by the morphism
$x_a\circ\phi_Q\colon E\to\mathbb{P}^1$ from the base curve.  If $\phi_Q$ is
nonconstant, then $x_a(Q)$ is an element of $K_1\smallsetminus k$ of degree
$\deg(x)\deg(\tau_{-a})\deg(\phi_Q)=2\deg\phi_Q$ as a map from the base curve,
so $h(x_a(Q))=2\deg\phi_Q$ by Section~\ref{subsec:heights}.  If $\phi_Q$ is
constant, then $x_a(Q)\in\mathbb{P}^1(k)$ has height $0$.  So
$h_{\cO(2(a))}(Q)=2\deg\phi_Q+O(1)$, and by (H1)
$h_{\cO((a))}(Q)=\deg\phi_Q+O(1)$.

Now $\tau_b(z)=z+b$ satisfies $\tau_b^*(a_i)=(a_i-b)$, and
$\nu^*(a_i-b)=2R_i^+$ by (b).  So $(\tau_b\circ\nu)^*\bigl(\sum_i(a_i)\bigr)=2W_+$,
and $(\tau_b\circ\nu)(P_n')=[N-1]b+b=[N]b$, whose morphism is
$\phi_{[N]b}=[N]$, of degree $N^2$.  By (H2) for
$\tau_b\circ\nu\colon C'\to E_{K_1}$, by the fact above with
$\deg\sum_i(a_i)=D$, and by (H1),
\[
  h_{\cO(W_+)}(P_n')=\tfrac12\,h_{\cO(2W_+)}(P_n')+O(1)
  =\tfrac12\,h_{\cO(\sum_i(a_i))}([N]b)+O(1)=\tfrac12DN^2+O(1).
\]
In the same way $\tau_{-b}^*(-a_i)=(b-a_i)$ and $\nu^*(b-a_i)=2R_i^-$ give
$(\tau_{-b}\circ\nu)^*\bigl(\sum_i(-a_i)\bigr)=2W_-$.  Since
$(\tau_{-b}\circ\nu)(P_n')=[N-2]b$, with morphism $[N-2]$ of degree
$(N-2)^2$, we get $h_{\cO(W_-)}(P_n')=\tfrac12D(N-2)^2+O(1)$.  None of these
$O(1)$ terms depends on $n$.
\end{proof}

Since $\pi$ is \'etale, $\pi^*\omega_C=\omega_{C'}$, and by (c) and
\eqref{eq:cotangent} $\omega_{C'}\cong\cO(W_++W_-)$; accordingly the two
heights in (d) add up to $D\bigl((N-1)^2+1\bigr)=h(P_n)+O(1)$.

\begin{remark}\label{rem:cover}
(a) For $n$ large $P_n'$ does not lie on $W_+\cup W_-$, since $\nu(P_n')=\pm(a_i-b)$
would make $[N]b$ or $[N-2]b$ a constant point.  So near $P_n'$ the summand
$\cO(W_+)$ is generated by $\alpha_+$, and its image under
$\Omega_{C'/k}\otimes\kappa(P_n')\to\Omega_{K_1(P_n)/k}$ is zero, while the
image of $\cO(W_-)$ is not.  The discarded summand carries the height
$h_{\cO(W_+)}(P_n')=\tfrac12h(P_n)+O\bigl(\sqrt{h(P_n)}\bigr)$.

(b) Composing $\nu$ with the projection $E_{K_1}\to E$ gives a nonconstant
morphism from $C'$ to the constant elliptic curve $E$, and $r(C')<g(C')$: the relative form $dX/U$ is the
image of the global absolute form $\nu^*\omega$, so it lies in the kernel of
$\kappa_{C'}$ by the exactness of the cohomology sequence of
\eqref{eq:cotangent}.  The same cover is used for the points of
Theorem~\ref{thm:depth}.
\end{remark}

\section{Lower ranks, and the proof of Theorem~\ref{thm:main}}
\label{sec:lowrank}

\begin{proposition}\label{prop:lowrank}
Let $p$ be an odd prime, $g\ge2$ and $1\le r\le g-1$, let $k=\Fbar$ and
$K=k(t)$.  Let $q$ be a power of $p$ with $q\ge2g+2$, choose distinct
$a_1,\dots,a_{2g+2-r}\in\mathbb{F}_q$ and distinct nonzero
$c_1,\dots,c_r\in\mathbb{F}_q$, and let $C$ be the smooth projective curve over
$K$ with affine equation
\[
  Y^2=\prod_{i=1}^{2g+2-r}(X-a_i)\prod_{j=1}^{r}(X-t-c_j).
\]
Then $C$ has genus $g$ and $r(C)=r$.  For every $N=q^n$ with $n\ge1$, a point
$P_N\in C(\Kbar)$ with $X(P_N)=t^N$ is separable with $[K(P_N):K]=2$, and
\[
  h(P_N)=(g-1)N+O(1),\qquad d(P_N)=\frac{rN+2g-2-r}{2},
\]
with the $O(1)$ independent of $n$; hence
$h(P_N)/d(P_N)\to(2g-2)/r$ as $n\to\infty$.
\end{proposition}

\begin{proof}
The $2g+2$ roots are distinct, so $C$ has genus $g$.  By
Lemma~\ref{lem:hypKS} with $\partial=d/dt$, exactly the $r$ roots $t+c_j$
have $\partial\ne0$, and $r\le g$; so $r(C)=r$.  For $\xi=t^N$ we have
$\xi-a_i=(t-a_i)^N$, of odd order $N$ at $t=a_i$; since $N\ge q$ is divisible by $p$, each $t^N-t-c_j$ has degree $N$ and
derivative $-1$, hence $N$ simple zeros, disjoint for distinct $j$; and
$t=a_i$ is not among them, the value there being $-c_j\ne0$.  The degree
$(2g+2)N$ is even.  So $\beta=rN+2g+2-r>0$, and Lemma~\ref{lem:hyp} gives
$d(P_N)=-2+\beta/2=(rN+2g-2-r)/2$ and $h(P_N)=(g-1)h(t^N)+O(1)=(g-1)N+O(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(a) By Theorem~\ref{thm:upper}, applied to separable points, and
$\max\bigl((2g-2)/r,2\bigr)=A(g,r)$.

(b) For $r\le g-1$ take the curve and the points $P_{q^n}$ $(n\ge1)$ of
Proposition~\ref{prop:lowrank}; then $h\to\infty$ and
$h/d\to(2g-2)/r=A(g,r)$.  For $r=g$ take the curve $C_0$ over $K_0=\Fbar(x_b)$
and the points of Theorem~\ref{thm:maxrank}; then $h\to\infty$ and
$h/d\to2=A(g,g)$.  In both cases $K(P_n)/K$ is separable of degree $2$.

Finally, suppose $A'<A(g,r)$ were admissible.  Take $C$ and $P_n$ from (b)
and $\eps=(A(g,r)-A')/2$.  Then $h(P_n)\le(A'+\eps)d(P_n)+c$ for all $n$.
Since $h(P_n)\to\infty$ and $h(P_n)/d(P_n)$ has a finite positive limit,
$d(P_n)\to\infty$; dividing by $d(P_n)$ and letting $n\to\infty$ gives
$A(g,r)\le A'+\eps<A(g,r)$, a contradiction.
\end{proof}

\section{Bounded Frobenius depth}
\label{sec:depth}

In this section $p$ is odd, $k=\Fbar$, and the notation of
Sections~\ref{sec:maxrank} and~\ref{sec:cover} is in force, except for
symbols reintroduced locally.  Let
$\mathcal{A}=E\times E$ over $k$.  We identify $k(\mathcal{A})$ with the
function field $K_1(X,U)$ of $E_{K_1}$: the first factor carries the generic
point $b$, so its function field is $K_1$, and $X,U$ are the coordinates $x,y$
of the second factor.  For an integer $m\ne0$ let
$\Gamma_m=\{(z,[m]z)\}\subset\mathcal{A}$; it is a prime divisor, and its
local ring $\cO_{\mathcal{A},\Gamma_m}$ is the local ring of $E_{K_1}$ at the
$K_1$-point $[m]b$.  Its residue field $k(\Gamma_m)$ is a function field of
one variable over $k$.

Fix a local parameter $w$ of $E$ at $O$.  On $\mathcal{A}$ put
$S=w\otimes1=\mathrm{pr}_1^\#(w)$ and $T=1\otimes w=\mathrm{pr}_2^\#(w)$.  Call a
morphism $\alpha\colon E\to E$ \emph{pointed} if $\alpha(O)=O$; then
$\alpha^\#\colon\cO_{E,O}\to\cO_{E,O}$ is a local homomorphism, and we write
$\alpha(w)$ for the image of $w$ under its extension to the completion
$\widehat\cO_{E,O}$.  For $m\in\mathbb{Z}$ the morphism $[m]$ is pointed, and
$[m](w)$ is the power series of multiplication by $m$ on the formal group
$\widehat E$ of $E$ (see \cite[II, 2.6 and 2.7]{Mil21} and
\cite[Chapter~IV]{Sil09}).  The facts about these series that we use are
proved in Lemma~\ref{lem:formal}.

\begin{lemma}\label{lem:formal}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\widehat\cO_{E,O}=k[[w]]$ and $\widehat\cO_{\mathcal{A},(O,O)}=k[[S,T]]$.
  For pointed $\alpha,\beta\colon E\to E$ we have $\alpha(w)\in wk[[w]]$;
  the completed comorphism of $\alpha$ is $g(w)\mapsto g(\alpha(w))$, and that
  of $(\alpha,\beta)\colon E\to\mathcal{A}$ is
  $g(S,T)\mapsto g(\alpha(w),\beta(w))$.  In particular
  $(\alpha\circ\beta)(w)=\alpha(\beta(w))$.
\item Let $\mathrm{sub}=\mu\circ(\mathrm{pr}_1,[-1]\circ\mathrm{pr}_2)\colon
  \mathcal{A}\to E$, put $\Lambda(S,T)=\mu^\#(w)$ and
  $\Psi(S,T)=\mathrm{sub}^\#(w)$ in $k[[S,T]]$, and write
  $\alpha-\beta=\mathrm{sub}\circ(\alpha,\beta)$.  Then
  $(\alpha+\beta)(w)=\Lambda(\alpha(w),\beta(w))$ and
  $(\alpha-\beta)(w)=\Psi(\alpha(w),\beta(w))$, and $\Psi=(S-T)\,\Upsilon$
  with $\Upsilon\in k[[S,T]]$, $\Upsilon(0,0)=1$.  For $x,y\in wk[[w]]$ we
  write $x-_{\widehat E}y=\Psi(x,y)$.  For $m,m',c,d\in\mathbb{Z}$,
  $[m]-[m']=[m-m']$ and $[c]\circ[d]=[cd]$.
\item $[m](w)\equiv m\,w\pmod{w^2}$ for every $m\in\mathbb{Z}$.
\item $[p](w)\in w^pk[[w^p]]$, and $[p^j](w)\in(w^{p^j})$ for $j\ge0$.
\item If $n$ is odd, then $[n](w)\ne0$.  If $g,h\in wk[[w]]$ are nonzero,
  then $h(g)\ne0$.
\item Let $\mathcal{P},\mathcal{P}'\in k[[x_1,\dots,x_r]]$ and
  $g_i,g_i'\in wk[[w]]$.  If $\mathcal{P}\equiv\mathcal{P}'
  \pmod{(x_1,\dots,x_r)^N}$ and $g_i\equiv g_i'\pmod{w^N}$ for all $i$, then
  $\mathcal{P}(g_1,\dots,g_r)\equiv\mathcal{P}'(g_1',\dots,g_r')\pmod{w^N}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Identities between morphisms.}  Two morphisms $a,b\colon X\to E$, with
$X$ a reduced $k$-scheme of finite type, that agree on $X(k)$ are equal: their
equalizer is a closed subscheme of $X$ because $E$ is separated
\cite[Tag~01KM]{Stacks}; it contains every closed point, since these are
$k$-points ($k=\bar k$, Hilbert's Nullstellensatz), hence is all of $X$ as a set, because $X$ is
Jacobson \cite[Tag~02J6]{Stacks}; and $X$ is reduced.  Since $E(k)$ is an
abelian group with $\mu$ as addition and $[-1]$ as negation
\cite[I, Proposition~4.10]{Mil21}, the pointed morphisms $E\to E$ form an
abelian group under $+$, with zero $[0]=c_O$ and negation
$\alpha\mapsto[-1]\circ\alpha$, and $\alpha-\beta=\alpha+[-1]\circ\beta$.
Hence $[m]-[m']=[m-m']$ and $[c]\circ[d]=[cd]$: in each case both sides
induce the same map on $E(k)$.

(i) $\cO_{E,O}$ is a discrete valuation ring with uniformizer $w$, and
$k\subset\cO_{E,O}$ maps onto its residue field.  Hence every
$z\in\widehat\cO_{E,O}$ can be written $z=\sum_{i<N}a_iw^i+w^Nz_N$ with
$a_i\in k$, for every $N$, by subtracting residues successively; so
$k[[w]]\to\widehat\cO_{E,O}$ is onto, and it is injective because
$a\,w^{i}+(w^{i+1})$ with $a\ne0$ is nonzero in
$\widehat\cO_{E,O}/(w^{i+1})=\cO_{E,O}/(w^{i+1})$.

For $\mathcal{A}$, let $U=\Spec R$ be an affine open neighbourhood of $O$
with $w\in R$, and $\mathfrak{n}\subset R\otimes_kR$ the kernel of
$r\otimes r'\mapsto r(O)r'(O)$, so $\cO_{\mathcal{A},(O,O)}=(R\otimes_kR)_{\mathfrak{n}}$
and $\mathfrak n=\mathfrak m\otimes R+R\otimes\mathfrak m$, where
$\mathfrak m=\mathfrak m_O\cap R$ (the right side lies in $\mathfrak n$, and
the quotient by it is $(R/\mathfrak m)\otimes_k(R/\mathfrak m)=k$, so it is
maximal).  Each $r\in\mathfrak m$ satisfies $br=wa$
with $a,b\in R$, $b(O)\ne0$; so the maximal ideal of
$\cO_{\mathcal{A},(O,O)}$ is $(S,T)$.  Writing $r(w)\in k[[w]]$ for the image
of $r\in R$, the map $r\otimes r'\mapsto r(S)\,r'(T)$ sends
$(R\otimes R)\smallsetminus\mathfrak n$ to series with nonzero constant term,
hence to units, and so defines a local homomorphism
$\psi\colon\cO_{\mathcal{A},(O,O)}\to k[[S,T]]$ with $\psi(S)=S$,
$\psi(T)=T$; it extends continuously to $\hat\psi$ on the completion.  Let
$\theta\colon k[[S,T]]\to\widehat\cO_{\mathcal{A},(O,O)}$ send $S,T$ to
$S,T$.  Then $\hat\psi\theta$ is a continuous $k$-algebra map fixing $S$ and
$T$, so it is the identity (polynomials are dense).  Conversely, for
$z\in\cO_{\mathcal{A},(O,O)}$ and $N\ge1$ there is a polynomial $q$ with
$z\equiv q(S,T)$ modulo the $N$-th power of the maximal ideal (the residue
field is $k$ and the maximal ideal is $(S,T)$); applying $\theta\psi$ gives
$\theta\psi(z)\equiv q\equiv z$, so $\theta\hat\psi$ is the identity on a
dense subring, hence everywhere.  So $\theta$ is an isomorphism.

A local homomorphism of local rings is continuous for the adic topologies,
so the comorphisms extend to the completions; a continuous $k$-algebra map
out of $k[[w]]$ or $k[[S,T]]$ is determined by the images of the variables,
and if these lie in the maximal ideal it is substitution of them.  As
$\alpha^\#$ is local, $\alpha(w)\in wk[[w]]$.  Since
$\mathrm{pr}_1\circ(\alpha,\beta)=\alpha$, the comorphism of $(\alpha,\beta)$
sends $S=\mathrm{pr}_1^\#(w)$ to $\alpha(w)$, and likewise $T$ to
$\beta(w)$.  Finally $(\alpha\circ\beta)^\#=\beta^\#\circ\alpha^\#$ sends $w$
to $\beta^\#(\alpha(w))=\alpha(\beta(w))$.

(ii) By (i), $(\alpha+\beta)(w)=(\alpha,\beta)^\#\mu^\#(w)=\Lambda(\alpha(w),\beta(w))$,
and in the same way $(\alpha-\beta)(w)=\Psi(\alpha(w),\beta(w))$.  Now
$\mathrm{id}-c_O=\mathrm{id}$ and $\mathrm{id}-\mathrm{id}=c_O$, and
$c_O(w)=w(O)=0$; so $\Psi(w,0)=w$ and $\Psi(w,w)=0$.  In the variables $T$
and $V=S-T$ (an automorphism of $k[[S,T]]$) write
$\Psi=\Psi_0(T)+V\,\Upsilon$; setting $V=0$ gives $\Psi_0(T)=\Psi(T,T)=0$, so
$\Psi=(S-T)\Upsilon$.  Then $\Psi(S,0)=S\,\Upsilon(S,0)=S$ gives
$\Upsilon(S,0)=1$, so $\Upsilon(0,0)=1$.

(iii) For pointed $\alpha$ let $\alpha'(0)\in k$ be the coefficient of $w$ in
$\alpha(w)$.  By (ii), $\Psi\equiv S-T$ modulo $(S,T)^2$, so
$(\alpha-\beta)'(0)=\alpha'(0)-\beta'(0)$.  As $\mathrm{id}(w)=w$ and
$[m]-\mathrm{id}=[m-1]$, induction in both directions from $[0]'(0)=0$ gives
$[m]'(0)=m$.

(iv) By Section~\ref{sec:maxrank}, $\Omega_{E/k}=\cO_E\,\omega$ and
$[p]^*\omega=p\,\omega=0$.  The map $z\mapsto(z-z(O))+\mathfrak m_O^2$ is a
$k$-derivation of $\cO_{E,O}$ into $\mathfrak m_O/\mathfrak m_O^2$, since
$zz'-z(O)z'(O)\equiv z(O)(z'-z'(O))+z'(O)(z-z(O))$ modulo $\mathfrak m_O^2$;
it sends $w$ to a nonzero element, and it factors through an
$\cO_{E,O}$-linear map $\Omega_{E/k,O}\to\mathfrak m_O/\mathfrak m_O^2$, which
kills $\mathfrak m_O\,\Omega_{E/k,O}$.  So $dw\notin\mathfrak m_O\,\Omega_{E/k,O}$,
and as $\Omega_{E/k,O}=\cO_{E,O}\,\omega$ is free of rank one, $dw$ is a basis:
$\omega=u\,dw$ with $u\in\cO_{E,O}^\times$.  Define $D\colon\cO_{E,O}\to\cO_{E,O}$
by $dz=D(z)\,dw$.  It is a $k$-derivation with $D(w)=1$ and
$D(\mathfrak m_O^n)\subseteq\mathfrak m_O^{n-1}$, so it extends continuously
to $k[[w]]$, where it agrees with $d/dw$ on polynomials and hence everywhere.
Put $f=[p]^\#(w)\in\cO_{E,O}$, so that $f=[p](w)$ in $k[[w]]$.  Then
\[
  0=[p]^*\omega=[p]^\#(u)\,d f=[p]^\#(u)\,D(f)\,dw
\]
in $\Omega_{E/k,O}$, and $[p]^\#(u)$ is a unit; so $D(f)=0$.  Thus the formal
derivative of $[p](w)=\sum a_iw^i$ vanishes: $ia_i=0$ for all $i$, so
$a_i=0$ unless $p\mid i$, and $a_0=0$ by (i).  For $j\ge1$,
$[p^j](w)=[p]([p^{j-1}](w))$ by (i) and $[p^j]=[p]\circ[p^{j-1}]$, and this
lies in $\bigl([p^{j-1}](w)^p\bigr)\subseteq(w^{p^j})$ by induction.

(v) Let $\zeta\in k$ be a root of $G$ and $P=(\zeta,0)\in E(k)$.  The function
$x-\zeta$ has its only pole at $O$, the point at infinity, by
Construction~\ref{constr:main}, and this pole is double, because
$x\colon E\to\mathbb{P}^1$ has degree $[k(E):k(x)]=2$, so its pole divisor
has degree $2$ \cite[Tag~0AYZ]{Stacks};
and it vanishes only at $P$,
since $y^2=G(\zeta)=0$ there; so $\divi(x-\zeta)=2[P]-2[O]$, a principal
divisor having degree $0$ \cite[I, \S4]{Mil21}, and $2P=O$ by
\cite[I, Proposition~4.10]{Mil21}.  As $n$ is odd, $[n](P)=nP=P\ne O$, so
$[n]$ is not constant.  Its image is closed, $E$ being proper, and
irreducible, and contains two points, so it is $E$: $[n]$ is dominant, and
$[n]^\#\colon\cO_{E,O}\to\cO_{E,O}$ is the restriction of a field embedding
$k(E)\to k(E)$, hence injective.  So $[n]^\#(w)\ne0$ in $\cO_{E,O}$, which
embeds in its completion $k[[w]]$.  For the second claim, if
$g=c\,w^a+\cdots$ and $h=d\,w^b+\cdots$ with $c,d\ne0$ and $a,b\ge1$, then
$h(g)=d\,c^b\,w^{ab}+\cdots\ne0$.

(vi) Since each $g_i\in(w)$, every monomial of degree $\ge N$ in the $g_i$
lies in $(w^N)$, so $\mathcal P(g)\equiv\mathcal P'(g)$.  In
$k[[x,y]]=k[[x_1,\dots,x_r,y_1,\dots,y_r]]$ the series
$\mathcal P'(x)-\mathcal P'(y)$ vanishes under $y\mapsto x$, whose kernel is
$(x_1-y_1,\dots,x_r-y_r)$ (change variables $y=x+z$); substituting
$x\mapsto g$, $y\mapsto g'$ gives
$\mathcal P'(g)-\mathcal P'(g')\in(g_1-g_1',\dots,g_r-g_r')\subseteq(w^N)$.
\end{proof}

\begin{remark*}
Part~(iv) uses only $[p]^*\omega=p\,\omega$, proved in
Section~\ref{sec:maxrank}; it does not use the inseparable degree of $[p]$.
Part~(v) uses only a point of order two; it does not use $\deg[n]=n^2$.
\end{remark*}

\begin{lemma}\label{lem:slopes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $m\equiv m'\pmod{p^j}$ then $[m](w)\equiv[m'](w)\pmod{w^{p^j}}$.
  Hence for $\mu\in\mathbb{Z}_p$ the limit $[\mu](w)=\lim[m](w)$, over
  integers $m$ tending to $\mu$ $p$-adically, exists in $k[[w]]$.
\item If $\mu\ne\mu'$ in $\mathbb{Z}_p$, then $[\mu](w)\ne[\mu'](w)$.
\item For $\mu\in\mathbb{Z}_p$ let $\mathcal{G}_\mu$ be the formal curve
  $T=[\mu](S)$, with prime ideal $(T-[\mu](S))\subset k[[S,T]]$.  Call
  $\mu$ \emph{algebraic} if some curve $Z\subset\mathcal{A}$ through the
  origin has a local equation at the origin divisible by $T-[\mu](S)$ in
  $k[[S,T]]$.  The set of algebraic $\mu$ is countable.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $m-m'=p^jc$.  By Lemma~\ref{lem:formal}, (ii), (i) and (iv),
\[
  [m](w)-_{\widehat E}[m'](w)=[m-m'](w)=[c]\bigl([p^j](w)\bigr)\in(w^{p^j}),
\]
since $[m-m']=[c]\circ[p^j]$ and $[c](w)$ has no constant term.  By
Lemma~\ref{lem:formal}(ii) the left side is
$\bigl([m](w)-[m'](w)\bigr)\,\Upsilon([m](w),[m'](w))$, and the second factor
is a unit of $k[[w]]$ because $\Upsilon(0,0)=1$; so
$[m](w)\equiv[m'](w)\pmod{w^{p^j}}$.  Hence the $[m](w)$ form a Cauchy family
for the $w$-adic topology as $m\to\mu$; the limit $[\mu](w)$ does not depend
on the sequence, lies in $wk[[w]]$, and satisfies $[\mu](w)\equiv[m](w)
\pmod{w^{p^j}}$ whenever $m\equiv\mu\pmod{p^j}$.

(b) Write $\mu-\mu'=p^a\lambda$ with $\lambda\in\mathbb{Z}_p^\times$, and
choose integers $m_n\to\mu$ and $l_n\to\lambda$; then
$m_n'=m_n-p^al_n\to\mu'$.  By Lemma~\ref{lem:formal}(ii) and (i),
\[
  [m_n](w)-_{\widehat E}[m_n'](w)=[p^al_n](w)=[p^a]\bigl([l_n](w)\bigr).
\]
Fix $N$.  For $n$ large, (a) gives $[m_n](w)\equiv[\mu](w)$,
$[m_n'](w)\equiv[\mu'](w)$ and $[l_n](w)\equiv[\lambda](w)$ modulo $w^N$, so
by Lemma~\ref{lem:formal}(vi)
\[
  [\mu](w)-_{\widehat E}[\mu'](w)\equiv[p^a]\bigl([\lambda](w)\bigr)
  \pmod{w^N}.
\]
As $N$ is arbitrary, the two sides are equal.  Let $l$ be an integer with $l\equiv\lambda\pmod p$; then
$l\not\equiv0\pmod p$.  By (a) with $j=1$ and
Lemma~\ref{lem:formal}(iii), $[\lambda](w)\equiv[l](w)\equiv l\,w
\pmod{w^2}$, as $p\ge2$; so $[\lambda](w)\ne0$.  Also $[p^a](w)\ne0$ by
Lemma~\ref{lem:formal}(v), $p$ being odd.  So the right side is nonzero by
Lemma~\ref{lem:formal}(v).  If $[\mu](w)=[\mu'](w)$, the left side would be
$\Psi(g,g)=0$ with $g=[\mu](w)$, by Lemma~\ref{lem:formal}(ii).  Hence
$[\mu](w)\ne[\mu'](w)$.

(c) Since $k$ is countable, $\mathcal{A}$ has only countably many curves.  A
local equation $\varphi\ne0$ of a curve at the origin has finitely many prime
factors in the factorial ring $k[[S,T]]$.  The series $T-[\mu](S)$ are prime:
the automorphism $T\mapsto T+[\mu](S)$ of $k[[S,T]]$ carries $(T)$ onto
$(T-[\mu](S))$, and $k[[S,T]]/(T)\cong k[[S]]$ is a domain; the same change
of variables shows that $(T-[\mu](S))$ is the kernel of
$\varphi\mapsto\varphi(S,[\mu](S))$,
and by (b) two of them for distinct $\mu$ are not associate: if
$T-[\mu](S)=\upsilon\,(T-[\mu'](S))$ with $\upsilon$ a unit, substituting
$T=[\mu'](S)$ gives $[\mu'](S)-[\mu](S)=0$.  So each curve accounts for
finitely many $\mu$.
\end{proof}

For $\mu\in\mathbb{Z}_p$ and $j\ge1$ let $H_j=H_j(\mu)\subset\mathcal{A}$ be
the closed subscheme supported at the origin with ideal
$(S^{p^j},T-[\mu](S))$.  The kernel of the $j$-th power of Frobenius on $E$
is $\Spec k[w]/(w^{p^j})$, and by Lemma~\ref{lem:slopes}(a), $H_j$ is its
image under $z\mapsto(z,[m]z)$ for any integer $m\equiv\mu\pmod{p^j}$.  Hence
$H_j$ is a finite subgroup scheme of $\mathcal{A}$, contained in $\Gamma_m$
for every positive integer $m\equiv\mu\pmod{p^j}$, and translation by $H_j$
preserves such $\Gamma_m$.  The action $\mathcal{A}\times H_j\to\mathcal{A}$,
$(x,h)\mapsto x+h$, is the identity on underlying spaces, so it induces a ring
homomorphism
\[
  \tau_j\colon k(\mathcal{A})\longrightarrow
  k(\mathcal{A})\otimes_k\cO(H_j)=k(\mathcal{A})[w]/(w^{p^j}),
\]
congruent to the identity modulo $w$, which maps $\cO_{\mathcal{A},\Gamma}$
into $\cO_{\mathcal{A},\Gamma}[w]/(w^{p^j})$ for every prime divisor
$\Gamma$; here $\cO(H_j)=k[w]/(w^{p^j})$ through $S\mapsto w$.  If
$\Gamma=\Gamma_m$ with $m\equiv\mu\pmod{p^j}$, its reduction modulo the
maximal ideal is the homomorphism
$\tau_j^{\Gamma}\colon k(\Gamma)\to k(\Gamma)[w]/(w^{p^j})$ induced by the
action of $H_j$ on $\Gamma$.

\begin{lemma}\label{lem:rigidity}
Let $\mu\in\mathbb{Z}_p$ be non-algebraic, and let $m_1,m_2,\dots$ be distinct
positive integers converging $p$-adically to $\mu$; write
$\Gamma_n=\Gamma_{m_n}$.  Let $L$ be a finite extension of $k(\mathcal{A})$
and $f\in L\smallsetminus k$.  Then there are $n_0$ and $J$ such that for every
$n\ge n_0$ and every discrete valuation ring $\cO_w\subset L$ that contains $k$,
dominates $\cO_{\mathcal{A},\Gamma_n}$ and contains $f$, the residue
$f(w)$ in the residue field $\kappa(w)$ satisfies
$\depth_{\kappa(w)}(f(w))\le J$.
\end{lemma}

\begin{proof}
\emph{The case $L/k(\mathcal{A})$ separable.}  Let
$F(Z)=Z^d+\sum_{i<d}a_iZ^i\in k(\mathcal{A})[Z]$ be the minimal polynomial
of $f$.  For $a\in k(\mathcal{A})$ write
$\tau_j(a)-a=\sum_{l=1}^{p^j-1}\delta_{j,l}(a)\,w^l$ with
$\delta_{j,l}(a)\in k(\mathcal{A})$.  The normalization of $\mathcal{A}$ in
$L$ is \'etale over a dense open set $\mathcal{U}\subseteq\mathcal{A}$.

Suppose the lemma fails.  Then there are infinitely many $n$ and, for each,
a ring $\cO_{w_n}$ as in the statement, with
$\depth_{\kappa(w_n)}(f(w_n))\to\infty$ along these $n$.  Fix $j\ge1$, and let
$I_j$ be the set of these $n$ for which $m_n\equiv\mu\pmod{p^j}$,
$\depth_{\kappa(w_n)}(f(w_n))\ge j$, the generic point of $\Gamma_n$ lies in
$\mathcal{U}$, and the finitely many functions $a_i$ and $\delta_{j,l}(a_i)$
are regular along $\Gamma_n$.  Each condition excludes only finitely many $n$,
because the $\Gamma_n$ are distinct and a proper closed subset of
$\mathcal{A}$ contains only finitely many curves; so $I_j$ is infinite.

Let $n\in I_j$, and write $\bar a$ for the image of
$a\in\cO_{\mathcal{A},\Gamma_n}$ in $k(\Gamma_n)$.  Since $F$ is monic with
coefficients regular along $\Gamma_n$, $f_n=f(w_n)$ is a root of
$F_n(Z)=Z^d+\sum_{i<d}\bar a_iZ^i$.  Since $\Gamma_n$ meets $\mathcal{U}$,
the extension $\kappa(w_n)/k(\Gamma_n)$ is finite and separable, hence
formally \'etale, so $\tau_j^{\Gamma_n}$ extends uniquely to a ring
homomorphism $\tilde\tau\colon\kappa(w_n)\to\kappa(w_n)[w]/(w^{p^j})$
congruent to the identity modulo~$w$.  Write $f_n=h^{p^j}$ with
$h\in\kappa(w_n)$.  Then $\tilde\tau(h)=h+w\,\epsilon$ for some $\epsilon$,
and $\tilde\tau(f_n)=(h+w\epsilon)^{p^j}=h^{p^j}=f_n$ because $w^{p^j}=0$.
Applying $\tilde\tau$ to $F_n(f_n)=0$ and subtracting $F_n(f_n)=0$ gives
\[
  \sum_{i<d}\bigl(\tau_j^{\Gamma_n}(\bar a_i)-\bar a_i\bigr)f_n^{\,i}=0,
  \qquad\text{that is,}\qquad
  \sum_{i<d}\overline{\delta_{j,l}(a_i)}\,f_n^{\,i}=0\quad(1\le l<p^j).
\]
Let $Q_{j,l}(Z)=\sum_{i<d}\delta_{j,l}(a_i)Z^i$.  If $Q_{j,l}\ne0$, then,
$F$ being irreducible of degree $d>\deg Q_{j,l}$, the resultant
$\rho=\mathrm{Res}(F,Q_{j,l})$ (with $Q_{j,l}$ given formal degree $d-1$) is a
nonzero element of $k(\mathcal{A})$, regular along $\Gamma_n$.  As $F$ is
monic, its image $\bar\rho$ is the resultant of $F_n$ and $\bar Q_{j,l}$,
which is $\pm\prod\bar Q_{j,l}(\theta)$ over the roots $\theta$ of $F_n$;
so $\bar\rho=0$, because $f_n$ is a common root.  Thus $\rho$ vanishes along
the infinitely many distinct curves $\Gamma_n$, $n\in I_j$, which is
impossible.  Hence $Q_{j,l}=0$ for all $l$, that is, $\tau_j(a_i)=a_i$ for
all $i$, and this holds for every $j\ge1$.

Suppose some $a=a_i$ is not in $k$.  Choose $x_0\in\mathcal{A}(k)$ at which
$a$ is regular, and let $\varphi=a(x_0+\cdot)-a(x_0)$, a nonzero element of
the local ring of $\mathcal{A}$ at the origin.  Restricting the identity
$\tau_j(a)=a$ to $\{x_0\}\times H_j$ gives $a(x_0+h)=a(x_0)$ on $H_j$, that is,
$\varphi(S,[\mu](S))\equiv0\pmod{S^{p^j}}$.  As this holds for every $j$,
$\varphi(S,[\mu](S))=0$, so $T-[\mu](S)$ divides $\varphi$ in $k[[S,T]]$.
But $\varphi$ is a local equation at the origin of the translate by $-x_0$
of the zero divisor of $a-a(x_0)$, that is, a product of powers of local
equations of its components through the origin; as $T-[\mu](S)$ is prime in
$k[[S,T]]$, it divides the local equation of one such component $Z$, so $\mu$
would be algebraic.  This contradiction shows that every $a_i$ lies in $k$.  Then $f$
is algebraic over $k$, so $f\in k$, as $k$ is algebraically closed; this
contradicts the hypothesis.

\emph{The general case.}  Let $L_s$ be the separable closure of
$k(\mathcal{A})$ in $L$, and choose $c$ with $L^{p^c}\subseteq L_s$.  Then
$f^{p^c}\in L_s\smallsetminus k$.  Given $\cO_w$ as in the statement, the ring
$\cO_{w_s}=\cO_w\cap L_s$ is a discrete valuation ring of $L_s$ that
contains $k$ and $f^{p^c}$ and dominates $\cO_{\mathcal{A},\Gamma_n}$, and
$\kappa(w_s)\subseteq\kappa(w)$.  If $f(w)=h^{p^j}$ with $h\in\kappa(w)$, lift $h$
to $\hat h\in\cO_w$; then $\hat h^{p^c}\in\cO_{w_s}$, and
$f^{p^c}(w_s)=f(w)^{p^c}=\bigl(\hat h^{p^c}(w_s)\bigr)^{p^j}$ is a $p^j$-th power in
$\kappa(w_s)$.  So $\depth_{\kappa(w_s)}(f^{p^c}(w_s))\ge\depth_{\kappa(w)}(f(w))$,
and the separable case applied to $(L_s,f^{p^c})$ gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:depth}]
Let $A<2$.  Choose $e\ge1$ such that $2s/(s+1)>A$, where $s$ is the
inseparable degree of $[p^e]$; this is possible because $s\ge p^e$.  The set
$-1+p^e\mathbb{Z}_p^\times$ of $\mu\in\mathbb{Z}_p$ with $v_p(\mu+1)=e$ is
uncountable, so by Lemma~\ref{lem:slopes}(c) it contains a non-algebraic
$\mu$.  For $n\ge1$ let $m_n$ be the integer in $[p^n,2p^n)$ with
$m_n\equiv\mu\pmod{p^n}$.  The $m_n$ are distinct, tend to infinity, and
converge $p$-adically to $\mu$.  For $n>e$ we have $v_p(m_n+1)=e$, and
$m_n\equiv-1\pmod p$, so $p\nmid m_n(m_n-1)$; moreover
$[m_n+1]=[p^e]\circ[(m_n+1)/p^e]$ with the second factor separable, so
$[m_n+1]$ has inseparable degree $s$.

Let $P_n\in C(\overline{K_1})$ be a point with $X(P_n)=x([m_n]b)$.  By
Lemma~\ref{lem:disc}, for $n$ large (we discard the finitely many other $n$)
$P_n$ is separable with
$[K_1(P_n):K_1]=2$, $h(P_n)=2u\,m_n^2+O(1)\to\infty$, and
$d(P_n)=u\bigl((m_n+1)^2/s+(m_n-1)^2\bigr)+O(1)$; hence
\[
  \frac{h(P_n)}{d(P_n)}\longrightarrow\frac{2}{1/s+1}=\frac{2s}{s+1}>A .
\]

As in Proposition~\ref{prop:cover}(d), $P_n$ lifts to a point
$P_n'\in C'(K_1(P_n))$ with $U(P_n')=y([m_n]b)$, so that $\nu(P_n')=[m_n]b$;
the fibre of $\pi$ over $P_n$ consists of $P_n'$ and $\iota(P_n')$, where
$\iota$ is the involution $U\mapsto-U$ of $C'$ over $C$.  The valuation ring
of $C'$ at $P_n'$ dominates the local ring of $E_{K_1}$ at $[m_n]b$, which is
$\cO_{\mathcal{A},\Gamma_{m_n}}$.

Now let $V\to C$ be a finite morphism from an integral curve $V$ over $K_1$,
and $f\in K_1(V)\smallsetminus k$.  The $K_1(V)$-algebra
$K_1(V)\otimes_{K_1(C)}K_1(C')=K_1(V)[U]/(U^2-G(X))$ is a product of finitely
many fields $L^{(1)},\dots,L^{(\ell)}$, each finite over $K_1(C')$ and hence
over $k(\mathcal{A})$, and the automorphism $1\otimes\iota$ permutes them.
Let $Q$ be a closed point of $V$ over $P_n$ at which $f$ is regular.
Let $\cO_v$ be a discrete valuation ring of $K_1(V)$ dominating $\cO_{V,Q}$,
for instance a local ring of the normalization of $V$, which is finite over
$V$; then $f\in\cO_v$ and $\kappa(v)\supseteq K_1(Q)$.  The valuation $v$
extends to a valuation $w$ of some factor $L^{(\iota_0)}$; its restriction to $K_1(C')$ lies over the valuation of
$K_1(C)$ at $P_n$, so it is the valuation at $P_n'$ or at $\iota(P_n')$, and
after composing with $1\otimes\iota$ if necessary we may assume it is the
valuation at $P_n'$.  Then $\cO_w$ contains $k$ and $f$ and dominates
$\cO_{\mathcal{A},\Gamma_{m_n}}$, and $\kappa(w)\supseteq K_1(Q)$, so a $p^j$-th
power $f(Q)$ in $K_1(Q)$ gives a $p^j$-th power $f(w)$ in $\kappa(w)$; thus
$\depth_{K_1(Q)}(f(Q))\le\depth_{\kappa(w)}(f(w))$.  Lemma~\ref{lem:rigidity},
applied to each of the finitely many pairs $(L^{(\iota_0)},f)$, gives $n_0$
and $J$ that work for every $n\ge n_0$ and every such $Q$.
\end{proof}

\section{Related work}
\label{sec:related}

Vojta's conjecture on algebraic points \cite{Voj87} predicts, for curves over
number fields, an inequality of the shape \eqref{eq:one} with coefficient
one.  For curves over function fields of characteristic zero, Vojta proved
the inequality with coefficient $2+\eps$ \cite{Voj91}; see \cite[\S2.1]{KTV}.
McQuillan and Yamanoi have since replaced $2+\eps$ by $1+\eps$ in that
setting; see \cite[\S3.2.4]{KPS19}.

In characteristic $p$, Kim proved
$h(P)\le(2g-2)\,d(P)+O(h(P)^{1/2})$ for curves of genus $g>2$ whose
Kodaira--Spencer map is nonzero \cite[Theorem~1]{Kim97}, and the inequality
\eqref{eq:kim} when it has maximal rank \cite[Theorem~2]{Kim97}; see also
\cite[Theorem~2]{KTV}.  Kim's paper also records a construction of Voloch
\cite[pp.~45--46]{Kim97} and concludes from it that the first of these
inequalities ``is the best possible one that holds in general''
\cite[p.~46]{Kim97}, that is, that the multiplier $2g-2$ cannot be lowered
under the sole hypothesis that the Kodaira--Spencer map is nonzero.  We make no claim
of priority for anything that example shows.

Kim, Thakur and Voloch \cite{KTV} obtained the bounds \eqref{eq:ktv} for
every rank by modifying Kim's proof (\S2.2), discussed the points that are
tangent to the finitely many exceptional directions of Kim's argument, for
which they obtain the coefficient $2-2/g+\eps$ at maximal rank (\S2.3), and
applied the height inequalities to Diophantine approximation exponents of
algebraic power series (\S\S3--4).  They asked for the best multipliers
(\S6.0) and suggested \eqref{eq:one} at maximal rank (\S6.3).
Theorem~\ref{thm:main} shows that in odd characteristic the multipliers of
\eqref{eq:ktv} are the best ones for every genus and every rank.  For the
curves of Theorem~\ref{thm:maxrank}, Remark~\ref{rem:finite} shows that
excluding the points tangent to finitely many fixed rational directions does
not bring the coefficient below~$2$; compare \cite[\S2.3]{KTV}.
Kim, Thakur and Voloch note that examples of Voloch \cite{Vol95} attain,
for algebraic power series, the approximation exponent equal to half the
degree \cite[\S6.1]{KTV}, and that these examples show that the bound cannot
be halved under the sole hypothesis that the power series satisfies no
Riccati differential equation \cite[\S6.0]{KTV}.

Gasbarri \cite[Theorem~4.8 and \S4.6]{Gas} constructs surfaces over function fields of positive
characteristic, not birational to isotrivial ones, for which Vojta-type
height inequalities fail; the present paper concerns curves.

The examples of this paper have maximal, or any prescribed positive,
Kodaira--Spencer rank; their points are separable and quadratic, and at
maximal rank they have a coordinate that is not a $p$-th power and, after a
quadratic base change, avoid every fixed rational tangent direction; and with
\eqref{eq:ktv} they
determine the optimal coefficient for every $g\ge2$ and every rank in every
odd characteristic.  To our knowledge these constructions are new, and so
is the optimality they give, except at rank one and genus $g>2$, where Kim
states the optimality of $2g-2$ for the curves with nonzero Kodaira--Spencer map
\cite[p.~46]{Kim97}.  Characteristic two is not treated here.

\enlargethispage{2\baselineskip}
\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}